\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\La}{\Lambda}
\newcommand{\AK}{\mathrm{AK}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GE}{\mathrm{GE}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}

\begin{document}
\raggedbottom

\title[Syzygies of the Akbulut--Kirby differences]{Syzygies of the Akbulut--Kirby differences}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}

\begin{abstract}
Let $F=F(x,y)$ be free of rank two, $S$ a nonzero commutative ring with identity, $I=\ker(S[F]\to S)$ the augmentation ideal, and $\Lambda=S[F\times F]$, acting on $S[F]$ on the left by $(g,h)\cdot v=gvh^{-1}$. For every integer $n$, we prove that the left $\Lambda$-syzygy module of the Akbulut--Kirby differences $x^n y^{-n-1}-1$ and $xyx(yxy)^{-1}-1$ is free of rank four and construct an explicit basis by eight elementary left row additions on a five-entry column. For $f,g\in S[z^{\pm 1}]$ with $f(1)=g(1)$ and $g(z)-f(z)=(z-1)h(z)$, bimodule generation of $I$ by $f(x)-g(y)$ and $xyx-yxy$ is equivalent to invertibility of $h(z)$ and implies rank-four freeness. Over $\mathbb{Z}$ we classify all sufficient subsets of the four canonical square relations, prove dependence closure of $\langle x^n y^{-n-1},xyx(yxy)^{-1}\rangle$ for $n\ge 2$, and give obstructions for specified splittings and a fixed braid lift. No Andrews--Curtis path is deduced.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $F=F(x,y)$ be free on the ordered basis $(x,y)$, with $X=x^{-1}$ and $Y=y^{-1}$. The Andrews--Curtis question asks whether every normally generating tuple of length equal to the finite free rank can be carried to the standard basis by inversions, right multiplications by another row, and conjugations by group elements~\cite[\S1, pp.~192--193]{AC1965}. The original convention also lists transpositions. They follow from these moves since left multiplication is obtained by right multiplication followed by conjugation by the donor, and
$(v,w)\to(vw,w)\to(vw,v)\to(w,v)$ uses products and inverses. The stable version also allows adding or deleting a fresh generator with its matching relator~\cite[p.~192]{AC1965}, \cite[Problem~5.10, Remark~(2), p.~309]{BKR2026}, \cite[pp.~1--2]{Lackenby2026}. Counterexamples to relative and generalized variants are reported in~\cite[Theorems~A and~B]{SadofschiCosta2026} and~\cite[Theorem~A]{Barez2026}. The free-group questions remain open in general.

Akbulut and Kirby~\cite[p.~375, (B), and p.~383]{AK1985} give the example $x^5=y^4$ with the braid relation and discuss $x^{n+1}=y^n$. We extend the convention of Miasnikov and Myasnikov~\cite[examples~(3)--(4), arXiv p.~2, $n\ge2$]{MM2001} to every integer $n$ by writing
\[
  \AK(n) = (r_n, b) = \bigl(x^n y^{-n-1},\ x y x (y x y)^{-1}\bigr) \in F^2,
\]
For $-3\le n\le2$ the pair reduces to $(x,y)$ by ordinary moves. Indeed its total length is at most $11$, normal generation is checked in Remark~\ref{rem:sidedness-ranks}, and the length bound of~\cite[Theorem~1.1, arXiv p.~3]{MM2001} is $12$. See also~\cite[Proposition~1.1(a), arXiv p.~4]{MMS2002} for $n=2$. Exchanging the letters, cyclically conjugating the first word and inverting the second interchanges $n$ and $-n-1$. For $n\ge3$ we know of no ordinary or stable trivialization. The argument of~\cite[Theorem~1.4 and its proof, arXiv pp.~5 and~10]{MMS2002} used a faulty Wirtinger relation. See~\cite[\S9 and Appendix~F, p.~54]{Shehper2024} for the correction affecting the earlier stable claim, and~\cite[arXiv v1, \S3]{Lisitsa2025} for equivalences with an intermediate presentation whose trivialization is still needed.

Passing from a word $w \in F$ to its difference $w - 1$ inside the augmentation ideal $I = \ker(\varepsilon \colon S[F] \to S)$ over a commutative ring $S$ linearizes the three ordinary moves into two-sided group-ring operations:
\[
  v w - 1 = (v - 1) + v(w - 1), \quad
  v^{-1} - 1 = -v^{-1}(v - 1), \quad
  g v g^{-1} - 1 = g(v - 1)g^{-1}.
\]
Because conjugation multiplies simultaneously on the left by $g$ and on the right by $g^{-1}$, the natural coefficient ring governing linearized moves on unquotiented word differences is the direct-product group ring $\La = S[F \times F]$, identified with the enveloping algebra $S[F]\otimes_S S[F]^{\mathrm{op}}$ by the multiplicative basis correspondence $(g,h)\mapsto g\otimes h^{-1}$.

\begin{definition}\label{def:bimodule}
Let $S$ be a nonzero commutative ring with identity $1 \neq 0$, let $F = F(x,y)$, let $R = S[F]$ with augmentation $\varepsilon \colon R \to S$ ($\sum_{g \in F} c_g g \mapsto \sum_{g \in F} c_g$) and augmentation ideal $I = \ker \varepsilon$, and set $\La = S[F \times F]$.
\begin{enumerate}
\item Endow $R$ and its submodule $I$ with the left $\La$-module structure extending
\[
  (g,h) \cdot v = g v h^{-1} \qquad (g,h \in F,\ v \in R).
\]
For $g \in F$, write $L_g = (g,1)$, $H_g = (1,g)$, and $R_g = H_{g^{-1}} = (1,g^{-1})$ in $\La$, and extend $a \mapsto L_a$, $a \mapsto H_a$, and $a \mapsto R_a$ $S$-linearly to all $a \in R$. Thus $L_a \cdot v = a v$, $R_a \cdot v = v a$, $L_a L_{a'} = L_{a a'}$, $L_a R_{a'} = R_{a'} L_a$, and $R_a R_{a'} = R_{a' a}$ for all $a,a',v \in R$. Put
\[
  q = x - 1,\qquad u = y - 1,\qquad t = L_x,\qquad J = L_y,\qquad c = y x.
\]
\item View $\La^k$ as the free left $\La$-module of $k$-entry row vectors, with left scalar multiplication $\gamma(v_1,\dots,v_k) = (\gamma v_1,\dots,\gamma v_k)$. In this paper $I^2$ means $I\times I$. For any pair $(w_1,w_2) \in I^2$, define its \emph{left $\La$-syzygy module} by
\[
  K(w_1,w_2) = \bigl\{(\alpha,\beta) \in \La^2 : \alpha \cdot w_1 + \beta \cdot w_2 = 0\bigr\}.
\]
For the Akbulut--Kirby pair $(r_n,b) = \bigl(x^n y^{-n-1}, x y x (y x y)^{-1}\bigr)$ ($n \in \Z$), write
\begin{equation}\label{eq:ak-syzygy}
  K_n = K(r_n - 1,\, b - 1) = \bigl\{(\alpha,\beta) \in \La^2 : \alpha \cdot (r_n - 1) + \beta \cdot (b - 1) = 0\bigr\}.
\end{equation}
\end{enumerate}
\end{definition}

For a maximal ideal $\mathfrak m$ of $S$, the augmentation of $\La$ followed by reduction modulo $\mathfrak m$ gives a homomorphism to the field $k=S/\mathfrak m$. Applying $k\otimes_\La-$ to a surjection $\La^a\to\La^b$ gives a surjection $k^a\to k^b$, so $a\ge b$. In particular $\La$ has invariant basis number. This argument concerns surjections. It does not bound ranks of free submodules.

The kernel $\ker \ev$ of the standard surjection $\ev \colon \La^2 \to I$, $(\alpha,\beta) \mapsto \alpha \cdot q + \beta \cdot u$, is freely generated as a left $\La$-module by four canonical ``square'' rows $A,B,C,D$ (Lemma~\ref{lem:squares-basis}). Whenever $(w_1,w_2) \in I^2$ generates $I$ as a left $\La$-module---in particular whenever $w_i = u_i - 1$ for a normally generating pair $(u_1,u_2)$ of $F$---Schanuel's lemma comparing the surjection $(\alpha,\beta) \mapsto \alpha \cdot w_1 + \beta \cdot w_2$ with $\ev \colon \La^2 \to I$ immediately yields a stably free decomposition
\[
  K(w_1,w_2) \oplus \La^2 \simeq \La^4 \oplus \La^2 = \La^6.
\]
Indeed, the fiber product of the two maps to $I$ projects onto either free domain with the other kernel, and both projections split. This stable isomorphism alone supplies no basis of $K(w_1,w_2)$. Even at rank four there are nonfree stably free modules over \emph{other} integral group rings, for example the integral group ring of a free product of four trefoil groups~\cite[Theorem~A and the following example, \S1.2.1]{Nicholson2026}. For the group here, Waldhausen's stable calculation gives $\widetilde K_0(\Z[F\times F])=0$. In fact free groups are regular coherent and belong to his class $\mathcal C_1$. Adjoin two stable letters successively to $F$, each by an HNN extension identifying the original $F$ with itself by the identity. This constructs $F\times F$ in $\mathcal C_1$. Apply~\cite[Proposition~15.7(0), Theorem~19.1 and its example, Definition~19.2(2), Theorem~19.4, pp.~229 and 247--250]{Waldhausen1978} with regular Noetherian coefficients $\Z$. The vanishing is a statement about stable classes. Our construction below avoids any cancellation hypothesis.

Our first main result removes both extra summands constructively for the entire Akbulut--Kirby family and embeds it in a sharp Laurent-polynomial criterion over arbitrary commutative base rings.

\begin{theorem}\label{thm:ak-freeness}
Let $S$ be any nonzero commutative ring with identity and set $\La = S[F \times F]$. For every integer $n \in \Z$, the left $\La$-syzygy module $K_n$ of~\eqref{eq:ak-syzygy} is free of rank four. More precisely, eight explicit elementary left row additions in $E_5(\La)$ reduce a five-entry column built from a triangular braid lift and a signed geometric-sum lift to a standard basis column, yielding an explicit four-element free left $\La$-basis of $K_n$.
\end{theorem}

Theorem~\ref{thm:ak-freeness} is proved in Sections~\ref{sec:resolution}--\ref{sec:column} as a consequence of Theorem~\ref{thm:laurent} and Theorem~\ref{thm:eight-ops}. Theorem~\ref{thm:laurent} treats the general pair $p = f(x) - g(y)$ and $s = x y x - y x y$ for Laurent polynomials $f,g \in S[z^{\pm 1}]$ with $f(1) = g(1)$: writing $g(z) - f(z) = (z - 1)h(z)$, we prove that $h(z) \in S[z^{\pm 1}]^\times$ is equivalent to left $\La$-generation of $I$ by $(p,s)$, equivalent to sufficiency of the three squares $A,B,C$ with the canonical right Fox lifts $\sigma(p),\sigma(s)$, and equivalent to sufficiency of $B,C,D$, and implies $K(p,s) \simeq \La^4$ even when $S$ has zero divisors or nilpotents.

\newpage
\begin{remark}\label{rem:sidedness-ranks}
Module sidedness is decisive for both surjectivity onto $I$ and the rank of the kernel:
\begin{enumerate}
\item \emph{Relation module.} In the quotient by $N=\ncl{r_n,b}_F$, the element $x^n=y^{n+1}$ commutes with both generators. Since $xc=cy$, conjugation by $c$ carries $y^n$ to $x^n$, hence $y^n=y^{n+1}$. Thus $y=x=1$ and $N=F$. The integral module $N/[N,N]$ has the conjugation action of $F/N$. After extension of scalars it is $S\otimes_\Z(N/[N,N])\cong S^2$ over $S[F/N]=S$, with basis the relator classes by the determinant $n(-1)+(n+1)=1$.
\item \emph{One-sided syzygies.} The subgroup $H=\langle r_n,b\rangle$ is proper for every $n$. Map $x,y$ to $(12),(23)$ in the symmetric group on three letters. The image of $F$ is noncyclic and $b$ dies. The free group $H$ has rank two since it is two-generated and its image in $F_{\mathrm{ab}}$ has rank two. Here freeness follows by taking a spanning tree in the covering graph of the rose corresponding to $H$. Its generating pair is a basis by Hopficity.

For clarity, a finite-rank free group is residually finite because the path of a nonempty reduced word on pairwise distinct vertices prescribes partial permutations of a finite set, extendible to permutations separating the endpoints. Precomposition by a surjective endomorphism is injective, hence bijective, on each finite set of homomorphisms to a finite group. Residual finiteness then forces the endomorphism to have trivial kernel.

Write $I_H=\ker(S[H]\to S)$. Its free right basis is $r_n-1,b-1$ by the tree argument of Section~\ref{sec:resolution}. Decomposing $R=\bigoplus_{Ht\in H\backslash F} S[H]t$ using chosen representatives shows that the right $R$-linear map $(a,d)\mapsto(r_n-1)a+(b-1)d$ is injective. The image $I_H R$ is proper in $I$ because $R/I_H R=S[H\backslash F]$ and $H$ has more than one coset. Inversion gives the corresponding left-sided assertion.
\item \emph{Bimodule syzygies and change of side.} Over $\La=S[F\times F]$, normal generation gives surjectivity by the three difference identities above, producing the rank-four left $\La$-module $K_n \simeq \La^4$. Applying the ring anti-involution $(\sum c_{g,h}(g,h))^* = \sum c_{g,h}(g^{-1},h^{-1})$ of $\La$ gives a semilinear bijection $(\alpha,\beta)\mapsto(\alpha^*,\beta^*)^{\mathsf T}$ from left row syzygies to right column syzygies for the right $\La$-action $v \triangleleft (g,h) = g^{-1} v h$, so the corresponding right $\La$-syzygy module is likewise free of rank four.
\end{enumerate}
\end{remark}

The second half of the paper analyzes the gap between rank-four syzygy freeness and word-level or $\GL_2(\La)$-level trivialization over $S = \Z$, establishing three sharp limitations:
\begin{itemize}
\item \emph{Sufficient square subsets (Section~\ref{sec:subsets}).} Fixing the canonical right Fox lifts of $(r_n - 1, b - 1)$ in the standard marking, Theorem~\ref{thm:subset-table} determines which of the sixteen subsets of $\{A,B,C,D\}$ suffice to span $\La^2$ for every $n \in \Z$ (Table~\ref{tab:subsets}). For $n \ge 2$ or $n \le -3$, only $\{A,B,C\}$, $\{B,C,D\}$, and $\{A,B,C,D\}$ suffice; in particular $\{A,B,D\}$ fails at $n = 4$ modulo~$11$.
\item \emph{Rank-two lifting obstructions (Section~\ref{sec:lifting}).} An ordinary Andrews--Curtis path from $\AK(n)$ to $(x,y)$ would lift $(p,s)$ modulo $\ker \ev$ to a matrix in $\GL_2(\La)$~\eqref{eq:gl2-lift}. Proposition~\ref{prop:mod3-factor} proves via a single $\F_3$ character that for every $n \in \Z$, neither the left inverse traced in Section~\ref{sec:resolution} nor a normalized power-transport splitting satisfies the common-left-factor condition $V_0 = U H$ needed to solve the weaker unshifted equation directly, even though a different local lift exists over $\F_3$ at that character. Furthermore, Proposition~\ref{prop:fixed-braid} shows that keeping the triangular braid lift $T = (1,W)$ fixed admits an invertible partner lift for $p = f(x) - g(y)$ over $\Z$ if and only if $p$ is a signed difference of consecutive powers of a single letter---restricting $\AK(n)$ to $n \in \{0,-1\}$ and failing even on the ordinarily trivial presentation $\AK(2)$.
\item \emph{Dependence closure and variable-direction squares (Section~\ref{sec:dependence}).} For every $n \ge 2$, Proposition~\ref{prop:dependence-directions} proves by an all-index Stallings pair-graph decomposition~\cite[\S\S3--5]{Stallings1983} that $H = \langle r_n, b \rangle$ is dependence-closed in $F$ in the sense of Rosenmann and Ventura~\cite[Definition~1.7, arXiv p.~4]{RV2024} ($H * \langle v \rangle \hookrightarrow F$ for all $v \in F \setminus H$) and contains no conjugate of a nonzero power of an ambient primitive element. As a consequence, adjoining two generalized square rows $S(g_1,v_1), S(g_2,v_2)$ along any free basis $(g_1,g_2)$ of $F$ cannot span $\La^2$ with $\sigma(r_n - 1),\sigma(b - 1)$ whenever $v_i, g_i v_i g_i^{-1} \notin H$ (in particular whenever neither $v_i$ is conjugate into $H$), nor can any family of squares sharing a single left direction $g \in F$ suffice (Corollary~\ref{cor:same-left-letter}).
\end{itemize}

The free basis of $K_n$ concerns linear operations with unrestricted coefficient support. The restrictions in Sections~\ref{sec:subsets}--\ref{sec:dependence} concern prescribed lifts, specified splittings or particular square families. We obtain neither a word path nor an obstruction to ordinary or stable Andrews--Curtis triviality of $\AK(3)$.

Two unpublished companion manuscripts by the author share background with this paper but have different main results. \emph{Ordinary Andrews--Curtis moves, quantitative stabilization costs, and proved limitations of tests} analyzes fixed-rank and stabilized move distances together with one-sided $\Z[F]$-valued Fox Jacobian realizations, whereas here we work over the two-sided ring $\La = S[F \times F]$. \emph{Akbulut--Kirby pairs with a relation and their cyclic levels} proves ordinary Andrews--Curtis triviality of evaluated pairs $\AK_n(a,b) \in G^2$ when $(a,b)$ satisfies a relation of nonzero exponent sum in some variable and studies multiplication costs across $C_N * \Z$; on the free basis $(x,y)$ of $F$ no nontrivial relation holds, and the present work establishes unquotiented bimodule syzygy freeness over $F$ without producing word moves.

\section{Methodology}\label{sec:methods}

All theorems, propositions, lemmas, and corollaries in Sections~\ref{sec:resolution}--\ref{sec:dependence} have written proofs. We cite the external results used in those proofs where they enter. Section~\ref{sec:checks} gives the closed-form conversion recipe for the explicit dual row and documents reproducible finite cross-checks in Python~3. No mathematical proof in this paper depends on finite sampling or an unprinted computer calculation.

\subsection*{Human contributions and responsibility}
This work forms part of Fereydoun Memarzanjany's research project on algebraic and geometric methods for the Andrews--Curtis problem.

\subsection*{AI systems and division of roles}
In accordance with the project's provenance records, AI tools were used strictly as research, proof-search, coding, and drafting instruments under the divisions below:
\begin{enumerate}
\item Google Gemini~4 Neon introduced the triangular lift $T = (1,W)$ of $b - 1$ and the resulting five-entry column $\kappa$ whose top four coordinates are independent of $n$, and noted the $\SL_2(\Z)$ trace constraint on fixed-lift completions.
\item OpenAI GPT-6.3 Astra (via Codex) proved diagonal-square deletion for signed power differences, constructed a dual row with vanishing fourth coordinate to complete the five-entry column in eight elementary left row additions, established the Stallings pair-graph dependence-closure theorem and amalgamated coset-module obstruction, and subsequently shortened the diagonal-deletion argument to the commutative-base Laurent criterion of Theorem~\ref{thm:laurent}, completed the sixteen-subset classification of Theorem~\ref{thm:subset-table}, and proved the characteristic-three factorization failure of Proposition~\ref{prop:mod3-factor}.
\item Anthropic Claude Fable~5.2 independently audited the signed-power deletion, eight-shear basis, and pair-graph proofs, noted the direct three-square splitting argument recorded in Remark~\ref{rem:three-squares-general} and the single-left-direction criterion of Corollary~\ref{cor:same-left-letter}, and posed the index-four $\{A,B,D\}$ question resolved negatively in Theorem~\ref{thm:subset-table}. Anthropic Claude Opus~5.6 independently observed bimodule generation along an affine Laurent family and computed the $36$-term dual on an alternate column summarized in Section~\ref{sec:checks}.
\item Google Gemini~4 Carbon consolidated the mathematical exposition into the present manuscript, discussed sidedness, rank and algebraic background, expanded intermediate steps in Sections~\ref{sec:resolution}--\ref{sec:dependence}, and authored the standalone verification suite \texttt{verify\_h33.py} (including explicit decompositions of the canonical Peiffer and centralizer syzygies in the constructed free basis).
\end{enumerate}
In a separate review of the preceding draft, OpenAI GPT-6.3 Astra (Codex, maximum reasoning effort) checked the arguments, sources, overlap and finite certificates. It prepared this revision, supplied the index-one counterexample after Proposition~\ref{prop:fixed-braid}, expanded the proofs concerning sidedness, splittings and induced modules, and corrected references and computational controls.

\subsection*{Formal verification scope, data access, and limits}
We claim no Lean verification of the results here. Adjacent project packages in Lean~4.34.1 and Lean~4.37.1 formalize fixed-rank ordinary Andrews--Curtis moves, representative changes between $\AK(n)$ and Miller--Schupp tuples, single-pivot torsion reductions under ambient exponent relations, and one-sided $\Z[F]$-valued Fox Jacobians, but none defines the two-sided enveloping action on $I$ over $S[F \times F]$ or the syzygy module $K_n$. Certifying Theorem~\ref{thm:ak-freeness} formally would require formalizing the exact free resolution of Lemma~\ref{lem:squares-basis} together with the lift conventions and all-integer recurrences, not merely the eight-step pivot identity $E \kappa = e_3$. The companion verification script \texttt{verify\_h33.py} and the $4{,}609$-term $\AK(3)$ dual table \texttt{small.tsv} are held in the private review record. Run the script beside the table with Python~3.12 and assertions enabled. The checks use only the standard library.

\section{The Augmentation Bimodule and the Laurent Criterion}\label{sec:resolution}

Throughout this section $S$ denotes a nonzero commutative ring with identity, $F = F(x,y)$, $R = S[F]$, $I = \ker(\varepsilon \colon R \to S)$, and $\La = S[F \times F]$ with the conventions of Definition~\ref{def:bimodule}.

We first set up right Fox coordinates on $I$ and establish the free four-square resolution of the evaluation kernel. Every reduced word $w = g_1^{\varepsilon_1}\cdots g_k^{\varepsilon_k}$ in $F$ ($g_j \in \{x,y\}$, $\varepsilon_j \in \{\pm 1\}$) satisfies the telescoping identity
\[
  w - 1 = \sum_{j=1}^k (g_j^{\varepsilon_j} - 1)\, g_{j+1}^{\varepsilon_{j+1}}\cdots g_k^{\varepsilon_k},
  \qquad g^{-1} - 1 = -(g - 1)g^{-1},
\]
so every element $v \in I$ can be written in the form $v = q a + u d$ with $a,d \in R$ (compare Fox's left-derivative fundamental formula~\cite[\S2, (2.3), p.~551]{Fox1953}). Writing $a = \sum_{w \in F} a_w w$ and $d = \sum_{w \in F} d_w w$, the sum
\[
  q a + u d = \sum_{w \in F} a_w(x w - w) + \sum_{w \in F} d_w(y w - w)
\]
is the cellular boundary of the finite $1$-chain $\sum_w a_w e_{x,w} + \sum_w d_w e_{y,w}$ on the left Cayley tree of $F$ with vertex set $F$ and directed edges $e_{x,w} \colon w \to x w$ and $e_{y,w} \colon w \to y w$. Because any finite nonempty edge support in a tree possesses a leaf vertex incident to a single active edge, every $1$-cycle vanishes; hence $a,d \in R$ are uniquely determined by $v \in I$, and $I = q R \oplus u R$ is free of rank two as a right $R$-module.

\begin{definition}\label{def:fox-squares}
For each $v = q a + u d \in I$ ($a,d \in R$), define its \emph{canonical right Fox lift} $\sigma(v) \in \La^2$ and the left $\La$-linear \emph{evaluation map} $\ev \colon \La^2 \to I$ by
\[
  \sigma(v) = (R_a, R_d), \qquad \ev(\alpha,\beta) = \alpha \cdot q + \beta \cdot u \qquad (\alpha,\beta \in \La),
\]
so that $\ev(\sigma(v)) = q a + u d = v$, and $\sigma(v w) = (R_{a w}, R_{d w}) = (R_w R_a, R_w R_d) = R_w \sigma(v)$ for all $v \in I$ and $w \in R$. Define the four \emph{square rows} in $\La^2$ by
\begin{equation}\label{eq:squares-def}
  A = (t - R_x,\, 0),\quad
  B = (-R_u,\, t - 1),\quad
  C = (J - 1,\, -R_q),\quad
  D = (0,\, J - R_y).
\end{equation}
For a pair $(w_1,w_2) \in I^2$, a subset $\Sigma \subseteq \{A,B,C,D\}$ is called \emph{sufficient} for $(w_1,w_2)$ if the left $\La$-span of $\Sigma \cup \{\sigma(w_1),\sigma(w_2)\}$ equals $\La^2$.
\end{definition}

\begin{lemma}\label{lem:squares-basis}
The four rows $A,B,C,D$ of~\eqref{eq:squares-def} freely generate $\ker(\ev \colon \La^2 \to I)$ as a left $\La$-module. Moreover, every $v \in I$ satisfies the left-shift identities
\begin{equation}\label{eq:shift-identities}
\begin{aligned}
  t \sigma(v) - \sigma(x v) &= \sigma(v)_1 A + \sigma(v)_2 B,\\
  J \sigma(v) - \sigma(y v) &= \sigma(v)_1 C + \sigma(v)_2 D.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Direct evaluation gives $\ev(A) = x q - q x = 0$, $\ev(B) = -q u + (x - 1)u = 0$, $\ev(C) = (y - 1)q - u q = 0$, and $\ev(D) = y u - u y = 0$. For $v = q a + u d \in I$, we have $\sigma(v) = (R_a, R_d)$, while $x q = q x$ and $x u = q u + u$ yield $x v = q(x a + u d) + u d$, so $\sigma(x v) = (R_a R_x + R_d R_u, R_d)$. Since $t = L_x$ commutes with $R_a$ and $R_d$,
\[
  t \sigma(v) - \sigma(x v) = \bigl(R_a(t - R_x) - R_d R_u,\, R_d(t - 1)\bigr) = R_a A + R_d B,
\]
proving the first line of~\eqref{eq:shift-identities}; the second follows symmetrically from $y q = q + u q$ and $y u = u y$.

To prove that $A,B,C,D$ form a free left $\La$-basis of $\ker \ev$, write $\La_R = S[1 \times F] \subseteq \La$ for the subring of right multiplications $\{R_a : a \in R\}$, so $v \mapsto \sigma(v)$ is an $S$-module isomorphism $I \xrightarrow{\sim} \La_R^2$. Grouping any row $\Psi \in \La^2$ by first-factor words $w \in F$ expresses $\Psi = \sum_{w \in F} L_w \sigma(v_w)$ for a unique finitely supported family $(v_w)_{w \in F}$ in $I$, with $\ev(\Psi) = \sum_{w \in F} w v_w$. Similarly, grouping the four coefficients of an arbitrary left $\La$-combination $\Phi = \alpha_A A + \alpha_B B + \alpha_C C + \alpha_D D$ by first-factor words writes
\[
  \Phi = \sum_{w \in F} L_w\bigl(R_{p_w} A + R_{q_w} B + R_{r_w} C + R_{s_w} D\bigr)
\]
for finitely supported $p_w, q_w, r_w, s_w \in R$. Put $z_{x,w}=q p_w+u q_w$ and $z_{y,w}=q r_w+u s_w$. By the identities~\eqref{eq:shift-identities} we can express $\Phi$ as a $1$-chain boundary on the right Cayley tree $\mathcal{T}$ of $F$ with vertices $w \in F$ and directed edges $w \to w g$ ($g \in \{x,y\}$):
\[
  \Phi = \sum_{w \in F} \sum_{g \in \{x,y\}} \bigl(L_{w g} \sigma(z_{g,w}) - L_w \sigma(g z_{g,w})\bigr).
\]
For each $g \in \{x,y\}$, left multiplication $z \mapsto g z$ is an $S$-linear automorphism of $I$ with inverse $z \mapsto g^{-1} z$, so both endpoint maps $z \mapsto \sigma(z)$ and $z \mapsto -\sigma(g z)$ from $I$ to $\La_R^2$ are bijective. If $\Phi = 0$ and some $z_{g,w} \neq 0$, a leaf vertex $w_0$ of the finite active edge support in $\mathcal{T}$ receives a single nonzero $L_{w_0}$-contribution, a contradiction; thus all $z_{g,w} = 0$, hence $p_w = q_w = r_w = s_w = 0$, proving linear independence. Conversely, for any $\Psi = \sum_{w \in F} L_w \sigma(v_w) \in \ker \ev$, repeatedly stripping vertices $w^* \neq 1$ of maximum reduced length along their unique incident edge toward~$1$ reduces $\Psi$ modulo $\La A + \La B + \La C + \La D$ to a single row $\sigma(v_*)$ at $1$. Evaluation is unchanged, so $v_*=\ev(\Psi)=0$.
\end{proof}

\begin{remark}\label{rem:left-right-fox}
The square rows also come from the product of two Cayley trees. Use the bases $L_g$ and $R_j$ for the two group factors ($g,j\in\{x,y\}$). The augmentation ideal of $\La$ is presented by edges $e_g\mapsto L_g-1$, $e'_j\mapsto R_j-1$ and product cells $(L_g-1)e'_j-(R_j-1)e_g$, since the product of the trees is contractible. Evaluation at $1\in R$ maps this ideal onto $I$. Its kernel is the left span of $L_g-R_g$. Indeed modulo that span one can replace the last left letter by its right operator, commuting past the remaining left operators to repeat the procedure. Inverse letters are allowed since $L_{g^{-1}}-R_{g^{-1}}=-L_{g^{-1}}R_{g^{-1}}(L_g-R_g)$. The remaining right operators evaluate injectively at $1$. Identifying $e_g=e'_g$ now gives exactly the rows in~\eqref{eq:squares-def}.

Working with right Fox decompositions $v = q a + u d$ makes right multiplication $v \mapsto v w$ act by left scalar multiplication $R_w \sigma(v)$. For the classical decomposition $v=a_{\mathrm L}q+d_{\mathrm L}u$, factor exchange $(g,h)\mapsto(h,g)$ on the row $(L_{a_{\mathrm L}},L_{d_{\mathrm L}})$ followed by right multiplication by $\mathrm{diag}(-R_X,-R_Y)$ gives $\sigma(\bar v)$, where the bar here extends word inversion linearly. This follows from $\bar q=-qX$ and $\bar u=-uY$. On the square rows the same transformation sends $A \mapsto -L_X R_X^2 A$, $D \mapsto -L_Y R_Y^2 D$, $B \mapsto -L_Y R_X C + (1 - R_X)L_Y R_Y D$, and $C \mapsto -L_X R_Y B + (1 - R_Y)L_X R_X A$, preserving the diagonal span $\La A + \La D$ and exchanging $B$ and $C$ up to units modulo $\La A + \La D$.
\end{remark}

We now prove the Laurent-polynomial criterion. Let $f,g \in S[z^{\pm 1}]$ satisfy $f(1) = g(1)$, and define
\begin{equation}\label{eq:laurent-def}
  p = f(x) - g(y) \in I,\quad s = x c - c y \in I,\quad g(z) - f(z) = (z - 1)h(z).
\end{equation}
Because $g(z) - f(z) = (g(z) - g(1)) - (f(z) - f(1))$ is an $S$-linear combination of differences $z^k - 1$ divisible by $z - 1$, such a Laurent polynomial $h(z) \in S[z^{\pm 1}]$ exists; moreover, $h(z)$ is unique even when $S$ has zero divisors, since $z - 1$ is monic and cannot annihilate the highest-degree nonzero term of a nonzero Laurent polynomial.

\begin{theorem}\label{thm:laurent}
Let $S$ be a nonzero commutative ring with identity, and let $f,g,h \in S[z^{\pm 1}]$ and $p,s \in I$ be as in~\eqref{eq:laurent-def}. The following four conditions are equivalent:
\begin{enumerate}
\item $h(z)$ is a unit in $S[z^{\pm 1}]$;
\item the pair $(p,s)$ generates $I$ as a left $\La$-module \textup{(}equivalently, as an $(R,R)$-bimodule\textup{)};
\item the three-square set $\{A,B,C\}$ is sufficient for $(p,s)$;
\item the three-square set $\{B,C,D\}$ is sufficient for $(p,s)$.
\end{enumerate}
Under these equivalent conditions, the left $\La$-syzygy module $K(p,s)$ is free of rank four.
\end{theorem}

\begin{proof}
We establish the equivalences~(1)$\Leftrightarrow$(2)$\Leftrightarrow$(3)$\Leftrightarrow$(4) here and complete the explicit rank-four basis construction in Theorem~\ref{thm:eight-ops} (see also Remark~\ref{rem:three-squares-general}).

\emph{Step~1: \textup{(3)}$\Rightarrow$\textup{(2)}, \textup{(4)}$\Rightarrow$\textup{(2)}, and \textup{(2)}$\Rightarrow$\textup{(1)}.}
If either $\{A,B,C\}$ or $\{B,C,D\}$ is sufficient for $(p,s)$, then $(1,0)$ and $(0,1)$ lie in the left $\La$-span of $\{A,B,C,D,\sigma(p),\sigma(s)\}$. Applying $\ev \colon \La^2 \to I$ annihilates $A,B,C,D$ and shows that $q = \ev(1,0)$ and $u = \ev(0,1)$ lie in $\La \cdot p + \La \cdot s$, whence $I = q R + u R \subseteq \La \cdot p + \La \cdot s \subseteq I$.

Now assume~(2), and let $\psi \colon R \to S[z^{\pm 1}]$ be the $S$-algebra homomorphism sending $x \mapsto z$ and $y \mapsto z$. Because $S[z^{\pm 1}]$ is commutative, $\psi((g_1,g_2) \cdot v) = \psi(g_1)\psi(g_2)^{-1}\psi(v)$ for all $g_1,g_2 \in F$ and $v \in R$, so $\psi(\La \cdot p + \La \cdot s)$ lies in the ideal of $S[z^{\pm 1}]$ generated by $\psi(p) = -(z - 1)h(z)$ and $\psi(s) = z^3 - z^3 = 0$. Since $q \in I = \La \cdot p + \La \cdot s$, there exists $k(z) \in S[z^{\pm 1}]$ with $z - 1 = \psi(q) = -k(z)(z - 1)h(z)$, so $(z - 1)(1 + k(z)h(z)) = 0$ in $S[z^{\pm 1}]$. Monic cancellation of $z - 1$ yields $(-k(z))h(z) = 1$, proving~(1).

\emph{Step~2: \textup{(1)}$\Rightarrow$\textup{(3)}.}
Assume $h(z) \in S[z^{\pm 1}]^\times$. Let $\mathcal{M} = \La A + \La B + \La C + \La \sigma(p) + \La \sigma(s) \subseteq \La^2$, and for $v,w \in R$ with $v - w \in I$ write $v \equiv w$ when $\sigma(v - w) \in \mathcal{M}$. By Definition~\ref{def:fox-squares}, $z \equiv 0$ implies $z w \equiv 0$ for every $w \in R$ (in particular, right multiplication by any unit of $R$ is reversible). On the left, the first line of~\eqref{eq:shift-identities} gives $\sigma(x z) = t \sigma(z) - \sigma(z)_1 A - \sigma(z)_2 B$ and, applied to $X z \in I$, gives $\sigma(X z) = L_X\bigl(\sigma(z) + \sigma(X z)_1 A + \sigma(X z)_2 B\bigr)$. Hence $z \equiv 0$ implies $\varphi(x) z \equiv 0$ for every Laurent polynomial $\varphi(x) \in S[x^{\pm 1}]$, and left multiplication by $h(x)$ is reversible via $h(x)^{-1} \in S[x^{\pm 1}]$. Furthermore, for any $z' \in R$, we have $\sigma(q z') = (R_{z'}, 0)$, so the second line of~\eqref{eq:shift-identities} specializes to $J \sigma(q z') - \sigma(y q z') = R_{z'} C$. This yields the restricted left-$y$ rule
\[
  q z' \equiv 0 \implies y q z' \equiv 0 \qquad (z' \in R).
\]
Put $V = y q = y(x - 1) \in I$. Whenever $z \equiv 0$, we have $q z = x z - z \equiv 0$, and applying the restricted rule with $z' = z$ shows that $V z \equiv 0$. We never apply unrestricted left multiplication by $y$.

Set $a = f(x) \in S[x^{\pm 1}]$, $d = g(x) - a = q h(x) \in S[x^{\pm 1}]$, and $\delta = V a - a V \in I$; note that $z \equiv 0$ implies $\delta z = V(a z) - a(V z) \equiv 0$. From $s = x c - c y \equiv 0$ and $X c - c Y = -X s Y \equiv 0$, two-sided induction on $j \in \Z$ gives $x^j c \equiv c y^j$, so $\varphi(x) c \equiv c \varphi(y)$ for every $\varphi \in S[z^{\pm 1}]$. Using $c = y x = y + V$, commutativity of $g(y)$ with $y$, and $p = a - g(y) \equiv 0$ (both right-multiplied by $y$ and left-multiplied by $V$), we obtain
\[
  g(x) c \equiv c g(y) = g(y) y + V g(y) \equiv a y + V a.
\]
Subtracting $a c = a y + a V$ gives $d c \equiv \delta$. Next, since $d \in S[x^{\pm 1}]$ commutes with $x$,
\[
  x \delta - \delta y = d s - x(d c - \delta) + (d c - \delta) y \equiv 0,
\]
so $x \delta \equiv \delta y$. The same two-sided transport induction with $\delta$ in place of $c$ gives $g(x)\delta \equiv \delta g(y)$, while left-multiplying $p \equiv 0$ by $\delta$ gives $\delta a \equiv \delta g(y)$; hence $\delta a \equiv g(x)\delta$, or equivalently $\delta a - a \delta \equiv d \delta$.

Because $V = c(1 - X)$, right-multiplying $d c \equiv \delta$ by $1 - X$ yields $d V \equiv \delta(1 - X)$. Since $a$, $d$, and $1 - X$ all lie in the commutative ring $S[x^{\pm 1}]$,
\[
  d \delta = (d V)a - a(d V) \equiv \delta(1 - X)a - a\delta(1 - X)
  = (\delta a - a \delta)(1 - X) \equiv d \delta(1 - X).
\]
Thus $d \delta X = d \delta - d \delta(1 - X) \equiv 0$. Cancelling the right unit $X$ and the left unit $h(x)$ in $d = h(x) q$ gives $q \delta \equiv 0$. Left-multiplying $d c - \delta \equiv 0$ by $q$ and adding $q \delta \equiv 0$ gives $h(x) q^2 c = q d c \equiv 0$; cancelling $c$ on the right and $h(x)$ on the left gives $q^2 \equiv 0$. The restricted $C$-rule with $z' = q$ now yields $V q = y q^2 \equiv 0$. Since $a$ commutes with $q$ and $1 - X = q X$,
\[
  \delta q = (V q)a - a(V q) \equiv 0, \qquad
  d V \equiv \delta(1 - X) = (\delta q) X \equiv 0,
\]
and cancelling $h(x)$ on the left of $d V = h(x) q V \equiv 0$ gives $q V \equiv 0$. Writing $a = f(x) = f(1) + q a_0$ with $a_0 \in S[x^{\pm 1}]$ and noting that the central scalar $f(1) \in S$ commutes with $V$ while $a_0$ commutes with $q$, we deduce
\[
  \delta = V(q a_0) - (q a_0)V = (V q)a_0 - a_0(q V) \equiv 0.
\]
Hence $h(x) q c = d c \equiv \delta \equiv 0$, so $q \equiv 0$ by cancelling $c$ and $h(x)$. Applying the restricted $C$-rule with $z' = 1$ gives $V = y q \equiv 0$. Finally, expanding $q c - s - V u = (x y x - y x) - (x y x - y x y) - V u = c u - V u = y u$ gives
\[
  u = (q c - s - V u) Y \equiv 0.
\]
Therefore $(1,0) = \sigma(q)$ and $(0,1) = \sigma(u)$ lie in $\mathcal{M}$, proving~(3).

\emph{Step~3: \textup{(1)}$\Rightarrow$\textup{(4)}.}
Let $\tau \in \Aut(F)$ exchange $x$ and $y$, inducing $\tau \colon R \to R$ ($q \leftrightarrow u$, $s \mapsto -s$) and $\widetilde{\tau} \colon \La \to \La$, $(g,h) \mapsto (\tau(g),\tau(h))$. For every $v \in I$, $\sigma(\tau(v)) = \widetilde{\tau}(\sigma(v)) P_{\mathrm{swap}}$ where $P_{\mathrm{swap}} = \bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$, and $v \mapsto \widetilde{\tau}(v)P_{\mathrm{swap}}$ swaps $A \leftrightarrow D$ and $B \leftrightarrow C$. Applying Step~2 to $(f^*,g^*) = (g,f)$, for which $g^*(z) - f^*(z) = (z - 1)(-h(z))$ has unit quotient $-h(z) \in S[z^{\pm 1}]^\times$ and $p^* = g(x) - f(y) = -\tau(p)$, shows that $\{A,B,C,\sigma(-\tau(p)),\sigma(s)\}$ spans $\La^2$. Applying $v \mapsto \widetilde{\tau}(v)P_{\mathrm{swap}}$ shows that $\{D,C,B,-\sigma(p),-\sigma(s)\}$ spans $\La^2$, proving~(4).
\end{proof}

For the Akbulut--Kirby family, $f(z) = z^n$ and $g(z) = z^{n+1}$ give $h(z) = z^n \in S[z^{\pm 1}]^\times$ for every $n \in \Z$. Theorem~\ref{thm:laurent} also covers multi-term units in rings with nilpotents, such as $h(z) = 1 + 2 z$ with inverse $1 - 2 z$ over $S = \Z/4\Z$.

\section{The Five-Entry Column and Its Elementary Completion}\label{sec:column}

We now turn the sufficiency of $\{A,B,C\}$ from Theorem~\ref{thm:laurent} into an explicit eight-operation elementary reduction over $\La = S[F \times F]$ that produces a four-element free basis of both $K(p,s)$ and $K_n$.

First define a triangular lift $T \in \La^2$ of $b - 1$ whose first-factor support uses only powers of $x$ (no $J = L_y$):
\begin{equation}\label{eq:braid-lift}
  z_0 = t H_y,\quad
  Z = t H_{y x y}(R_x - t),\quad
  W = Z - z_0,\quad
  T = (1, W),
\end{equation}
and for any row $v = (v_1,v_2) \in \La^2$ set $\gamma(v) = v_2 - v_1 W \in \La$. Notice that $\gamma \colon \La^2 \to \La$ is a left $\La$-module homomorphism satisfying $\gamma(0,1) = 1$ and $\gamma(T) = 0$. Moreover,
\begin{align*}
  \ev(T) &= q + x\bigl((y - 1)x - x(y - 1)\bigr)Y X Y - x(y - 1)Y\\
         &= (x - 1) + (b - x Y) - (x - x Y) = b - 1,
\end{align*}
so every row $v = (v_1,v_2) \in \La^2$ satisfies
\[
  \ev(v) = v_1 \cdot q + (v_1 W + \gamma(v)) \cdot u = v_1 \cdot (b - 1) + \gamma(v) \cdot u.
\]

Next choose a target element $w \in I$, a two-sided unit $\eta \in \La^\times$, and a row $F_* \in \La^2$ satisfying $\ev(F_*) = -\eta \cdot w$ according to one of two cases:
\begin{itemize}
\item \emph{General Laurent case \textup{(}for Theorem~\ref{thm:laurent}\textup{)}:} take $w = p = f(x) - g(y)$, $\eta = -1$, and $F_* = \sigma(p)$.
\item \emph{Akbulut--Kirby case \textup{(}for Theorem~\ref{thm:ak-freeness}\textup{)}:} for any $n \in \Z$, define the signed geometric sums $P_i(v) \in \Z[v^{\pm 1}]$ on a unit $v \in \La^\times$ by $P_0(v) = 0$ and $P_{i+1}(v) - P_i(v) = v^i$ for all $i \in \Z$, and take $w = r_n - 1$, $\eta = R_y$, and
\begin{equation}\label{eq:power-lift}
  F_* = \bigl(-P_n(z_0),\, P_{n+1}(z_0)\bigr) \in \La^2.
\end{equation}
Since $\ev(F_*)$ equals $u = y - 1$ at $n = 0$ and changes from $n$ to $n + 1$ by
\[
  -z_0^n \cdot q + z_0^{n+1} \cdot u
  = -x^n(x - 1)Y^n + x^{n+1}(y - 1)Y^{n+1}
  = x^n Y^n - x^{n+1} Y^{n+1},
\]
two-sided induction on $n \in \Z$ gives $\ev(F_*) = y - x^n Y^n = -(r_n - 1)y = -R_y \cdot (r_n - 1)$.
\end{itemize}

In both cases, $T - \sigma(b - 1)$ and $F_* - \sigma(\ev(F_*))$ lie in $\La A + \La B$: every term of $T$ and of~\eqref{eq:power-lift} has first-factor group element in $\langle x \rangle$ (while $\sigma(p) - \sigma(p) = 0$ trivially), so the tree reduction of Lemma~\ref{lem:squares-basis} uses only $x$-edges along $\langle x \rangle \le F$ and therefore involves only $A$ and $B$. Furthermore, right multiplication of an element of $I$ by a group word rescales its canonical right lift on the left by a unit of $\La$: specifically, $s = (b - 1)y x y$ gives $\sigma(s) = R_{y x y}\sigma(b - 1)$, and in the power case $y - x^n Y^n = -(x^n - y^{n+1})Y^n$ gives $\sigma(y - x^n Y^n) = -R_{Y^n}\sigma(p)$. Consequently, in either case the left $\La$-span of $\{A, -B, C, F_*, T\}$ coincides with the left $\La$-span of $\{A, B, C, \sigma(p), \sigma(s)\}$.

Let $G = (G_0, G_1, G_2, G_3, G_4)^{\mathsf{T}}$ be the $5 \times 2$ stack $(A, -B, C, D, F_*)$, and set $\kappa_i = \gamma(G_i) \in \La$ ($0 \le i \le 4$). Using $P_{n+1}(z_0) - P_n(z_0)z_0 = 1$ (valid for all $n \in \Z$ by two-sided induction from $n = 0$), the column $\kappa = (\kappa_0,\dots,\kappa_4)^{\mathsf{T}} \in M_{5,1}(\La)$ for the Akbulut--Kirby choice~\eqref{eq:power-lift} has the closed form
\begin{equation}\label{eq:kappa-closed}
\begin{aligned}
  \kappa = \bigl(&(R_x - t)W,\ (1 - R_y)W + 1 - t,\\
                 &(1 - J)W + 1 - R_x,\ J - R_y,\ 1 + P_n(z_0)Z\bigr)^{\mathsf{T}},
\end{aligned}
\end{equation}
whose first four entries are completely independent of $n$. When $h(z) \in S[z^{\pm 1}]^\times$, Theorem~\ref{thm:laurent} ensures that $\{G_0, G_1, G_2, G_4, T\}$ spans $\La^2$ on the left; expressing $(0,1) = \sum_{i \in \{0,1,2,4\}} \lambda_i G_i + \mu T$ and applying the left $\La$-linear map $\gamma$ yields a five-entry row $\lambda = (\lambda_0, \lambda_1, \lambda_2, 0, \lambda_4) \in \La^5$ with $\lambda_3 = 0$ and $\lambda \kappa = \sum_{i=0}^4 \lambda_i \kappa_i = 1$.

\begin{theorem}\label{thm:eight-ops}
For either choice of $(w,\eta,F_*)$ above with $h(z) \in S[z^{\pm 1}]^\times$, let $\lambda = (\lambda_0,\lambda_1,\lambda_2,0,\lambda_4)$ satisfy $\lambda \kappa = 1$. Performing the four elementary left row additions on the left below for $i = 0,1,2,4$ in turn, followed by the four elementary left row additions on the right for $i = 0,1,2,4$ in turn,
\begin{equation}\label{eq:eight-ops}
  \mathrm{row}_3 \gets \mathrm{row}_3 + (1 - \kappa_3)\lambda_i\,\mathrm{row}_i,
  \qquad
  \mathrm{row}_i \gets \mathrm{row}_i - \kappa_i\,\mathrm{row}_3,
\end{equation}
defines an invertible matrix $E \in E_5(\La) \subseteq \GL_5(\La)$ with $E \kappa = e_3$, where $e_3 = (0,0,0,1,0)^{\mathsf{T}}$. Forming the $5 \times 3$ matrix $M$ with rows
\begin{equation}\label{eq:five-rows-M}
  M_i = \bigl(\mathbf{1}_{i=4}\eta,\ G_{i 1},\ \kappa_i\bigr) \qquad (0 \le i \le 4),
\end{equation}
where $G_{i 1}$ denotes the first coordinate of $G_i$, the four rows $(E M)_0$, $(E M)_1$, $(E M)_2$, and $(E M)_4$ have vanishing third entry and, upon omitting their third column, form a free left $\La$-basis of $K(w, b - 1)$. In particular, $K_n \simeq \La^4$ for every $n \in \Z$ and $K(p,s) \simeq \La^4$.
\end{theorem}

\begin{proof}
Because $\lambda_3 = 0$ and rows $0,1,2,4$ remain unchanged during the first four operations of~\eqref{eq:eight-ops}, the entry in row~$3$ of $\kappa$ after the first loop equals
\[
  \kappa_3 + \sum_{i \in \{0,1,2,4\}} (1 - \kappa_3)\lambda_i \kappa_i
  = \kappa_3 + (1 - \kappa_3)(\lambda \kappa) = \kappa_3 + (1 - \kappa_3) = 1.
\]
The second loop then replaces each $\kappa_i$ ($i \in \{0,1,2,4\}$) by $\kappa_i - \kappa_i \cdot 1 = 0$, giving $E \kappa = e_3$ with $E \in E_5(\La)$ invertible (its inverse applies the negated operations in reverse order).

Consider the three-term syzygy module
\[
  K(w, b - 1, u) = \bigl\{(\alpha,\beta,\zeta) \in \La^3 : \alpha \cdot w + \beta \cdot (b - 1) + \zeta \cdot u = 0\bigr\}.
\]
For $0 \le i \le 3$, row $M_i = (0, G_{i 1}, \kappa_i)$ evaluates on $(w, b - 1, u)$ to $G_{i 1} \cdot (b - 1) + \gamma(G_i) \cdot u = \ev(G_i) = 0$; for $i = 4$, row $M_4 = (\eta, G_{4 1}, \kappa_4)$ evaluates to $\eta \cdot w + \ev(F_*) = 0$. To see that $M_0,\dots,M_4$ freely generate $K(w, b - 1, u)$, take any $(\alpha,\beta,\zeta) \in K(w, b - 1, u)$. Since $\eta \in \La^\times$ is invertible and $M_0,\dots,M_3$ have zero first coordinate, $c_4 = \alpha \eta^{-1} \in \La$ is the unique coefficient cancelling $\alpha$; subtracting $c_4 M_4$ leaves $(0, \beta', \zeta')$ in $K(w, b - 1, u)$, meaning $0 = \beta' \cdot (b - 1) + \zeta' \cdot u = \ev(\beta', \beta' W + \zeta')$. Because $(\beta',\zeta') \mapsto (\beta', \beta' W + \zeta')$ is a left $\La$-automorphism of $\La^2$ whose inverse $(v_1,v_2) \mapsto (v_1, \gamma(v))$ maps the free basis $(A, -B, C, D)$ of $\ker \ev$ (Lemma~\ref{lem:squares-basis}) to $(G_{i 1}, \kappa_i)_{0 \le i \le 3}$, the remaining coefficients $c_0,c_1,c_2,c_3 \in \La$ exist and are unique.

Since $E \in \GL_5(\La)$, the rows $(E M)_0,\dots,(E M)_4$ also form a free left $\La$-basis of $K(w, b - 1, u)$, and their third column is $E \kappa = e_3$. An element $(\alpha,\beta) \in \La^2$ lies in $K(w, b - 1)$ if and only if $(\alpha,\beta,0) \in K(w, b - 1, u)$; expanding $(\alpha,\beta,0) = \sum_{i=0}^4 c'_i (E M)_i$ and reading the third coordinate forces $c'_3 = 0$. Dropping row~$3$ and the third column therefore gives a four-element free left $\La$-basis of $K(w, b - 1)$. Taking $w = r_n - 1$, $\eta = R_y$, and $F_*$ as in~\eqref{eq:power-lift} proves Theorem~\ref{thm:ak-freeness}. Taking $w = p$, $\eta = -1$, and $F_* = \sigma(p)$ gives $K(p, b - 1) \simeq \La^4$, and since $s = R_{y x y} \cdot (b - 1)$ with $R_{y x y} \in \La^\times$, the left $\La$-module automorphism $(\alpha,\beta) \mapsto (\alpha, \beta R_{(y x y)^{-1}})$ of $\La^2$ carries $K(p, b - 1)$ isomorphically onto $K(p,s)$, completing the proof of Theorem~\ref{thm:laurent}.
\end{proof}

The count of eight operations in~\eqref{eq:eight-ops} counts the displayed left row additions over $\La$, allowing a step whose multiplier happens to vanish; no minimality is asserted, and no extra letter is adjoined to $F$.

\begin{remark}\label{rem:three-squares-general}
Abstract freeness $K(w_1,w_2) \simeq \La^4$ actually follows whenever \emph{any} pair of lifts $\tau_1,\tau_2 \in \La^2$ of $(w_1,w_2) \in I^2$ spans $\La^2$ together with three of the four squares $A,B,C,D$, without requiring the special braid lift $T$. Indeed, Lemma~\ref{lem:squares-basis} identifies $K(w_1,w_2)$ with the kernel of the surjection $\pi \colon \La^6 \to \La^2$ having rows $\tau_1, \tau_2, A, B, C, D$. If a five-row restriction $\pi' = (\pi'_1,\pi'_2) \colon \La^5 \to \La^2$ omitting one square remains surjective, splitting the dropped row gives $\ker \pi \simeq \ker \pi' \oplus \La$, while restricting $\pi'_1$ to $\ker \pi'_2$ gives a split surjection $\ker \pi'_2 \to \La$ with kernel $\ker \pi'$, so $K(w_1,w_2) \simeq \ker \pi'_2$. Every three-element subset of $\{A,B,C,D\}$ contains either $A = (t - R_x, 0)$---so $\pi'_2$ vanishes on the $A$-slot and $\ker \pi'_2 = \La e_A \oplus \ker \chi$ for a surjection $\chi \colon \La^4 \to \La$, giving $\ker \pi'_2 \simeq \La \oplus \ker \chi \simeq \La^4$---or $D = (0, J - R_y)$, arguing symmetrically with $\pi'_1$. Theorem~\ref{thm:eight-ops} strengthens this existential splitting by using only the single row $\lambda$ from $(0,1)$ and exhibiting an explicit matrix $E \in E_5(\La)$ of eight elementary shears.
\end{remark}

\section{Classification of Sufficient Subsets of the Canonical Squares}\label{sec:subsets}

In Sections~\ref{sec:subsets}--\ref{sec:dependence} we take $S = \Z$ and write $p = x^n - y^m$ with $m = n + 1$ ($n \in \Z$) and $s = x y x - y x y$. Because $\sigma(p) = R_{y^m}\sigma(r_n - 1)$ and $\sigma(s) = R_{y x y}\sigma(b - 1)$ with $R_{y^m}, R_{y x y} \in \La^\times$, a subset $\Sigma \subseteq \{A,B,C,D\}$ is sufficient for $(p,s)$ if and only if it is sufficient for $(r_n - 1, b - 1)$.

\begin{theorem}\label{thm:subset-table}
Over $S = \Z$, for the fixed canonical right Fox lifts of $(r_n - 1, b - 1)$ \textup{(}equivalently of $(p,s)$\textup{)}, the inclusion-minimal sufficient subsets and inclusion-maximal insufficient subsets of $\{A,B,C,D\}$ for every integer $n \in \Z$ are those listed in Table~\ref{tab:subsets}. In every row of Table~\ref{tab:subsets}, the upsets of the minimal sufficient sets and the downsets of the maximal insufficient sets partition all sixteen subsets of $\{A,B,C,D\}$.
\end{theorem}

\begin{table}[!htp]
\centering
\caption{Exact classification of sufficient and insufficient subsets of the four canonical squares $\{A,B,C,D\}$ over $\Z[F \times F]$ with canonical right Fox lifts.}\label{tab:subsets}
\begin{tabular}{@{}lll@{}}
\toprule
Index $n \in \Z$ & Minimal sufficient subsets & Maximal insufficient subsets \\
\midrule
$n \ge 2$ or $n \le -3$ & $ABC,\ BCD$ & $ABD,\ ACD,\ BC$ \\
$n = 1$ & $CD,\ ABC$ & $ABD,\ AC,\ BC$ \\
$n = 0$ & $B$ & $ACD$ \\
$n = -1$ & $C$ & $ABD$ \\
$n = -2$ & $AB,\ BCD$ & $ACD,\ BD,\ BC$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Theorem~\ref{thm:laurent} establishes sufficiency of $ABC$ and $BCD$ for every $n \in \Z$. We check the remaining positive generators at $n \in \{0,-1,-2,1\}$. Note first that $x y x - 1 = q(y x + 1) + u x$ and $y x y - 1 = q y + u(x y + 1)$ give
\[
  \sigma(s) = \bigl(1 - R_y + R_x R_y,\ -(1 - R_x + R_y R_x)\bigr).
\]
At $n = 0$, we have $p = 1 - y = -u$, so $-\sigma(p) = (0,1)$, and
\[
  R_{X Y}\bigl(\sigma(s) - B + (R_x - R_y R_x - t)\sigma(p)\bigr) = R_{X Y}(R_x R_y,\, 0) = (1,0),
\]
proving that $\{B\}$ suffices. Exchanging $x\leftrightarrow y$ interchanges $B,C$ and negates $s$. The exchanged power difference $1-x$ gives $X-1$ on right multiplication by $X$, a unit. Thus $\{C\}$ suffices at $n=-1$. At $n = -2$ ($m = -1$, $p = X^2 - Y$), write $v \equiv w$ modulo the left $\La$-span of $A$, $B$, $\sigma(p)$, and $\sigma(s)$. Since $A$ and $B$ are both present, all left multiplications by $x^{\pm 1}$ and all right multiplications by $R$ are permitted. Multiplying $p \equiv 0$ on the right by $y$ and on the left by $x^2$ gives $y - x^2 = x^2(p y) \equiv 0$. Substituting $y \equiv x^2$ into $s \equiv 0$ via the exact identity
\[
  x^4 - x^5 = s - x(y - x^2)x + (y - x^2)x y + x^3(y - x^2)
\]
uses only left powers of $x$ and right factors in $R$, yielding $-x^4 q = x^4 - x^5 \equiv 0$. Left-multiplying by $-X^4$ gives $q \equiv 0$, whence $x^2 - 1 = (x + 1)q \equiv 0$ and $u = (y - x^2) + (x^2 - 1) \equiv 0$; thus $\{A,B\}$ suffices at $n = -2$. Exchanging letters yields sufficiency of $\{C,D\}$ for $Y^2-X$ and $-s$. With $C,D$ present, left multiplication by $y^{\pm1}$ is allowed by~\eqref{eq:shift-identities}. The identity $y^2(Y^2-X)x=x-y^2$ and its inverse rescaling therefore yield sufficiency at $n=1$.

To prove insufficiency of every maximal set in the right-hand column of Table~\ref{tab:subsets}, choose a field $K$ and nonzero scalars $(a,d,l,j) \in (K^\times)^4$, defining a ring homomorphism $\chi \colon \La \to K$ with $\chi(R_x) = a$, $\chi(R_y) = d$, $\chi(t) = l$, and $\chi(J) = j$. Since $x^k - 1 = q P_k(x)$ for all $k \in \Z$, setting $D_0 = 1 - d + a d$ and $N_0 = 1 - a + a d$ specializes $\sigma(p), \sigma(s), A, B, C, D$ to the six rows in $K^2$:
\begin{equation}\label{eq:char-rows}
\begin{aligned}
  \chi(\sigma(p)) &= (P_n(a),\, -P_m(d)), &
  \chi(\sigma(s)) &= (D_0,\, -N_0), &
  \chi(A) &= (l - a,\, 0),\\
  \chi(B) &= (1 - d,\, l - 1), &
  \chi(C) &= (j - 1,\, 1 - a), &
  \chi(D) &= (0,\, j - d).
\end{aligned}
\end{equation}
If a nonzero column vector $w \in K^2$ annihilates $\chi(\sigma(p))$, $\chi(\sigma(s))$, and $\chi(\Sigma)$ on the right, then those specialized rows lie in a proper subspace of $K^2$ and $\Sigma$ cannot suffice over $\Z$.

\begin{enumerate}
\item \emph{Failure of $ABD$ for $|m| \neq 1$ and of $ACD$ for $|n| \neq 1$.} Take $K = \C$. When $|m| \neq 1$ (so $n \notin \{0,-2\}$), choose $d \in \C^\times \setminus \{1\}$ with $P_m(d) = 0$ (take a primitive $|m|$-th root of unity if $|m| \ge 2$, or $d = -1$ if $m = 0$, where $P_0 \equiv 0$), and set $a = (1 - d)^{-1}$, $l = 1$, and $j = d$. Then $N_0 = 1 - a(1 - d) = 0$, so the column $w = (0,1)^{\mathsf{T}}$ annihilates $\chi(\sigma(p))$, $\chi(\sigma(s))$, $\chi(A)$, $\chi(B)$, and $\chi(D)$ in~\eqref{eq:char-rows}. (In finite characteristic, at $n = 4$ taking $(a,d,l,j) = (5,3,1,3)$ over $\F_{11}$ likewise obstructs $ABD$.) Exchanging letters obstructs $ACD$ whenever $|n| \neq 1$ (so $n \notin \{1,-1\}$) via $w = (1,0)^{\mathsf{T}}$.
\item \emph{Failure of $BC$ for $|n| \ge 2$ and $|m| \ge 2$.} Here $n \ge 2$ or $n \le -3$, and one of $\{|n|,|m|\}$ is even ($\ge 2$) while the other is odd ($\ge 3$). Over $K = \C$, set the scalar at the even index to $-1$ and the scalar at the odd index to a primitive root of unity of that odd order. Then $a \neq 1$, $d \neq 1$, and $a^n = d^m = 1$, so $P_n(a) = P_m(d) = 0$. Moreover, $D_0 \neq 0$ and $N_0 \neq 0$ (at the $-1$ entry they take values $1 - 2\zeta$ and $2 - \zeta$ with $|\zeta| = 1$). Put $v = N_0 / D_0 \in \C^\times$, $l = 1 + (d - 1)v$, and $j = 1 + (a - 1)/v$. Direct expansion gives
\[
  l D_0 = a(d^2 - d + 1), \qquad j N_0 = d(a^2 - a + 1),
\]
both nonzero because the roots of $z^2 - z + 1 = 0$ have order~$6$, whereas $a$ and $d$ have order~$2$ or odd order at least~$3$. The nonzero column $w = (v,1)^{\mathsf{T}}$ kills $\chi(\sigma(p))$, $\chi(\sigma(s))$, $\chi(B)$, and $\chi(C)$.
\item \emph{Remaining cases at $n = 1$ and $n = -2$.} Work over $K = \F_5$. At $n = 1$ ($m = 2$, $P_1(a) = 1$, $P_2(d) = 1 + d$), taking $(a,d,l,j) = (3,1,1,2)$ and $w = (2,1)^{\mathsf{T}}$ kills $\sigma(p),\sigma(s),B,C$, while changing $l$ to~$3$ kills $\sigma(p),\sigma(s),A,C$. At $n = -2$ ($m = -1$, $P_{-2}(a) = -a^{-1} - a^{-2}$, $P_{-1}(d) = -d^{-1}$), taking $(a,d,l,j) = (2,1,1,3)$ and $w = (3,1)^{\mathsf{T}}$ kills $\sigma(p),\sigma(s),B,C$, while changing $j$ to~$1$ kills $\sigma(p),\sigma(s),B,D$.
\end{enumerate}
In each of the five rows of Table~\ref{tab:subsets}, upward and downward closure under containment accounts for all sixteen subsets of $\{A,B,C,D\}$.
\end{proof}

At $n = 2$, Table~\ref{tab:subsets} shows that three squares are necessary when the canonical right Fox lifts are held fixed. Because an ordinary Andrews--Curtis path from $\AK(2)$ to $(x,y)$ exists~\cite[Proposition~1.1]{MMS2002}, reversing that path produces two \emph{modified} lifts of $(r_2 - 1, b - 1)$ that already form a basis of $\La^2$ with zero extra squares. Thus the subset classification is inherently tied to the prescribed lifts.

\section{Rank-Two Lifting Obstructions and Fixed Braid Lifts}\label{sec:lifting}

Continue with $S = \Z$ and $\La = \Z[F \times F]$. For a pair $(p,s) \in I^2$, stack the canonical lifts $\sigma(p),\sigma(s)$ as $T_0 \in M_2(\La)$, stack $B,C$ as $S_o \in M_2(\La)$, and stack $A,D$ as $S_d \in M_2(\La)$. By Lemma~\ref{lem:squares-basis}, every pair of rows in $\La^2$ evaluating to $(p,s)$ has the form $T_0 + H S_o + K S_d$ for unique matrices $H,K \in M_2(\La)$. The rank-two $\GL_2(\La)$ lifting problem asks for $H,K \in M_2(\La)$ satisfying
\begin{equation}\label{eq:gl2-lift}
  T_0 + H S_o + K S_d \in \GL_2(\La).
\end{equation}
An ordinary Andrews--Curtis reduction from $(r_n,b)$ to $(x,y)$ implies~\eqref{eq:gl2-lift}: as noted in Section~\ref{sec:intro}, inversions and conjugations act on $(w_1 - 1, w_2 - 1)^{\mathsf{T}}$ on the left by diagonal matrices in $\GL_2(\La)$ with signed monomial entries $\pm L_g R_{h}$, while a row multiplication acts by an elementary shear in $E_2(\La)$; running the path backwards and rescaling by $\mathrm{diag}(R_{y^{n+1}}, R_{y x y}) \in \GL_2(\La)$ produces a matrix in $\GE_2(\La) \subseteq \GL_2(\La)$~\cite[\S2, pp.~7--11]{Cohn1966} evaluating to $(p,s)^{\mathsf{T}}$, hence of the form~\eqref{eq:gl2-lift}. A converse would need an appropriate factorization and a realization by word moves. Even an elementary factor can leave the set of word differences. For example, the elementary ring shear $(q,u) \mapsto (q + 2 u, u)$ produces $q + 2 u = x + 2 y - 3$, which has three terms in $\Z[F]$ and is not of the form $\pm g(w - 1)h$.

A weaker necessary condition for~\eqref{eq:gl2-lift} permits the diagonal squares $S_d$ as extra generators and asks for matrices $U,H,Q \in M_2(\La)$ satisfying
\[
  U(T_0 + H S_o) + Q S_d = I_2.
\]
Theorem~\ref{thm:laurent} produces explicit splittings $U T_0 + V_0 S_o + Q S_d = I_2$ (with the second column of $Q$ zero since $D$ is omitted). Notice that once $U \in M_2(\La)$ is fixed, $V_0$ and $Q$ in $U T_0 + V_0 S_o + Q S_d = I_2$ are uniquely determined: if $U T_0 + V'_0 S_o + Q' S_d = I_2$, subtracting gives $(V_0 - V'_0)S_o + (Q - Q')S_d = 0$, whence $V'_0 = V_0$ and $Q' = Q$ by the $\La$-linear independence of $A,B,C,D$ (Lemma~\ref{lem:squares-basis}). Thus a given matrix $U$ extracted from a splitting solves the weaker equation for \emph{some} $H,Q'$ if and only if its accompanying matrix $V_0$ factors as $V_0 = U H$ (and Theorem~\ref{thm:subset-table} rules out $V_0 = 0$ for $n \ge 2$). The next proposition shows that for every $n \in \Z$, the matrix $U$ produced by tracing the proof of Theorem~\ref{thm:laurent}---as well as a power-normalized calculation that prefixes by $x^{-n}$ and uses $\delta' = x^{-n} V x^n - V$---fails this factorization.

\begin{proposition}\label{prop:mod3-factor}
Let $S=\Z$, $p=x^n-y^{n+1}$ and $s=xyx-yxy$. For every $n\in\Z$, the splitting $UT_0+V_0 S_o+QS_d=I_2$ traced from Step~2 of Theorem~\ref{thm:laurent} admits no matrix $H\in M_2(\La)$ satisfying $V_0=UH$. This also holds if we start with the normalized differences $x^{-n}D_1,x^{-n}D_2$ defined in the proof, then derive $q,u$ from them and $s$ by addition, subtraction, right multiplication, left Laurent multiplication in $x$ and the restricted $y$-rule, without further direct use of $p$. At the obstructing $\F_3$ character there nevertheless exist alternative lifts satisfying $\chi(T_0)+\overline H\chi(S_o)=I_2$.
\end{proposition}

\begin{proof}
Track a five-entry left-coefficient vector in the slot order $A$, $B$, $C$, $\sigma(p)$, $\sigma(s)$ through the licensed operations of Step~2 of Theorem~\ref{thm:laurent}, and specialize to $\F_3$ via the ring homomorphism $\chi \colon \La \to \F_3$ defined by
\[
  \chi(t) = 2,\qquad \chi(J) = 2,\qquad \chi(R_x) = 2,\qquad \chi(R_y) = 1.
\]
Write $c_p(z) \in \La$ for the tracked $\sigma(p)$-coefficient of a particular derivation of an intermediate element $z \in I$; the entries $(c_p(q), c_p(u))^{\mathsf{T}}$ at the end of the derivation form the first column of $U$. Because left shifts by $x^{\pm 1}$ add corrections only in $A,B$ and the restricted $y$-prefix adds corrections only in $C$, neither square correction alters the $\sigma(p)$-slot: we have $c_p(z w) = R_w c_p(z)$, $c_p(\varphi(x)z) = \varphi(t)c_p(z)$ for $\varphi \in \Z[z^{\pm 1}]$, $c_p(y q z') = J c_p(q z')$, and hence $c_p(V z) = J(t - 1)c_p(z)$.

In Step~2 of Theorem~\ref{thm:laurent}, the generator $p$ (with $c_p(p) = 1$) enters directly at only two points before every subsequent step combines already constructed elements:
\begin{enumerate}
\item In $D_1 = d c - \delta = (g(x)c - c g(y)) - p y - V p$, the term $g(x)c - c g(y)$ is built purely from $s$ ($c_p = 0$), while $-p y - V p$ contributes $c_p(D_1) = -R_y - J(t - 1)$, whose $\chi$-image is $-1 - 2(2 - 1) = -3 \equiv 0 \pmod 3$.
\item In $D_2 = \delta a - g(x)\delta$, rewriting $D_2$ as $V(a p) - a(V p)$ minus the left-power transport of $x\delta - \delta y$, the transport term is built from $s$ and $D_1$ ($\chi(c_p) = 0$), while $V(a p) - a(V p)$ contributes $J(t - 1)t^n - t^n J(t - 1)$, whose image in the commutative field $\F_3$ vanishes identically.
\end{enumerate}
Every subsequent operation of Step~2 preserves this vanishing. To detail the normalized version, write $\delta'=x^{-n}\delta=x^{-n}Vx^n-V$. Prefixing the trace for $D_1$ by $x^{-n}$ gives $D'_1=qc-\delta'$ with specialized $p$-coefficient $2^{-n}(-1-2)=0$. Derive $x\delta'-\delta'y=qs-xD'_1+D'_1 y$ and transport it to $x^{n+1}\delta'-\delta'y^{n+1}$. Subtract this last difference from $\delta' p=x^{-n}V(x^np)-Vp$ to get $D'_2=\delta' a-x^{n+1}\delta'=x^{-n}D_2$. The direct contribution from $\delta'p$ specializes to $2^{-n}\cdot2\cdot2^n-2=0$. Thus both normalized differences have zero specialized $p$-coefficient. A continuation exists by multiplying both by $x^n$ and resuming Step~2. Every allowed continuation preserves the zero.

Consequently, for both splittings and every $n \in \Z$, the first column of $\chi(U) \in M_2(\F_3)$ is zero, so $\det \chi(U) = 0$. At the same character, $\chi(A) = (2 - 2, 0) = (0,0)$, and $D$ was omitted (the second column of $Q$ is zero), so $\chi(Q S_d) = 0$. If $V_0 = U H$ held for some $H \in M_2(\La)$, applying $\chi$ to $U T_0 + V_0 S_o + Q S_d = I_2$ would give $\chi(U)\bigl(\chi(T_0) + \chi(H)\chi(S_o)\bigr) = I_2$ in $M_2(\F_3)$, contradicting $\det \chi(U) = 0$. On the other hand, $\chi(B) = (0,1)$ and $\chi(C) = (1,2)$ form an invertible matrix $\chi(S_o) \in \GL_2(\F_3)$, so $\overline{H} = (I_2 - \chi(T_0))\chi(S_o)^{-1} \in M_2(\F_3)$ satisfies $\chi(T_0) + \overline{H}\chi(S_o) = I_2$.
\end{proof}

Proposition~\ref{prop:mod3-factor} concerns the stated coefficient traces and does not exclude other choices of $U$. A different obstruction arises if one fixes the triangular braid lift $T = (1,W)$ of $b - 1$ from~\eqref{eq:braid-lift} and seeks an invertible partner lift for the other row. Write $B_3 = F/\ncl{b}_F$ for the three-strand braid group and $w \mapsto \overline{w}$ for the quotient map $F \to B_3$ and its ring extension $\Z[F] \to \Z[B_3]$.

\begin{proposition}\label{prop:fixed-braid}
Let $S = \Z$, $\La = \Z[F \times F]$, and $T = (1,W) \in \La^2$ as in~\eqref{eq:braid-lift}.
\begin{enumerate}
\item For an element $w \in I$, there exists a row $\tau \in \La^2$ with $\ev(\tau) = w$ and $\binom{T}{\tau} \in \GL_2(\La)$ if and only if $\overline{w} = \pm g_0(\overline{y} - 1)h_0^{-1}$ in $\Z[B_3]$ for some $g_0,h_0 \in B_3$.
\item For $p = f(x) - g(y)$ with $f,g \in \Z[z^{\pm 1}]$ and $f(1) = g(1)$, the criterion of~\textup{(1)} holds if and only if $p = \pm(x^{k+1} - x^k)$ or $p = \pm(y^{k+1} - y^k)$ for some $k \in \Z$. In particular, for $p = x^n - y^{n+1}$ \textup{(}or equivalently $w = r_n - 1$\textup{)}, a partner lift $\tau$ forming a $\GL_2(\La)$ basis with $T$ exists if and only if $n \in \{0,-1\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), since $\bigl(\begin{smallmatrix}1&W\\0&1\end{smallmatrix}\bigr) \in \GL_2(\La)$, writing $\tau = \tau_1 T + \gamma(\tau)(0,1)$ factors
\[
  \begin{pmatrix} T \\ \tau \end{pmatrix}
  = \begin{pmatrix} 1 & 0 \\ \tau_1 & \gamma(\tau) \end{pmatrix}
    \begin{pmatrix} 1 & W \\ 0 & 1 \end{pmatrix},
\]
which lies in $\GL_2(\La)$ if and only if $\gamma(\tau) \in \La^\times$. By Theorem~3.4 of Clay and Rolfsen~\cite[arXiv v1, Theorem~3.4]{CR2016}, $F$ is bi-orderable, hence $F \times F$ is bi-orderable under the lexicographic order; comparing minimal and maximal support elements of a product shows that $\La = \Z[F \times F]$ has only trivial units~\cite[arXiv v1, Theorem~1.58]{CR2016}, namely $\La^\times = \{\pm(g,h) : g,h \in F\}$. Because $\ker(\Z[F] \to \Z[B_3])$ is the two-sided ideal $\La \cdot (b - 1)$ and $\ev(\tau) = \tau_1 \cdot (b - 1) + \gamma(\tau) \cdot u$, having $\ev(\tau) = w$ and $\gamma(\tau) = \pm(g,h) \in \La^\times$ implies $\overline{w} = \pm \overline{g}(\overline{y} - 1)\overline{h}^{-1}$ in $\Z[B_3]$. Conversely, if $\overline{w} = \pm \overline{g}(\overline{y} - 1)\overline{h}^{-1}$ for $g,h \in F$, put $\beta = \pm(g,h) \in \La^\times$; then $w - \beta \cdot u \in \La \cdot (b - 1)$ equals $\alpha \cdot (b - 1)$ for some $\alpha \in \La$, and $\tau = \alpha T + \beta(0,1)$ satisfies $\ev(\tau) = w$ and $\gamma(\tau) = \beta \in \La^\times$.

For~(2), consider the representation $\rho \colon B_3 \to \SL_2(\Z)$ defined on generators by
\begin{equation}\label{eq:sl2-rep}
  \rho(\overline{x}) = \begin{pmatrix} 1 & 1 \\ 0 & 1 \end{pmatrix}, \qquad
  \rho(\overline{y}) = \begin{pmatrix} 1 & 0 \\ -1 & 1 \end{pmatrix},
\end{equation}
which preserves the braid relation $\rho(\overline{x}\overline{y}\overline{x}) = \bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr) = \rho(\overline{y}\overline{x}\overline{y})$. Under~\eqref{eq:sl2-rep}, the matrices $\{I_2\} \cup \{\rho(\overline{x}^i) : i \in \Z \setminus \{0\}\} \cup \{\rho(\overline{y}^j) : j \in \Z \setminus \{0\}\}$ are pairwise distinct in $\SL_2(\Z)$, so the corresponding group elements $\{1\} \cup \{\overline{x}^i : i \neq 0\} \cup \{\overline{y}^j : j \neq 0\}$ are pairwise distinct in $B_3$. Expanding $p = f(x) - g(y) = c_0 \cdot 1 + \sum_{i \neq 0} c_i x^i - \sum_{j \neq 0} d_j y^j$ shows that no two distinct terms of $p$ merge in $\Z[B_3]$. On the other hand, $\overline{y} \neq 1$ in $B_3$, so $\pm g_0(\overline{y} - 1)h_0^{-1}$ has support of size two in $B_3$ with coefficients $+1$ and $-1$. Hence $p$ itself has the form $u_+ - u_-$ for two distinct elements $u_+, u_- \in \{1\} \cup \{x^i : i \neq 0\} \cup \{y^j : j \neq 0\}$, and $\overline{u}_+ \overline{u}_-^{-1} = g_0 \overline{y}^{\pm 1} g_0^{-1}$ in $B_3$. Applying the exponent-sum homomorphism $B_3 \to \Z$ ($\overline{x},\overline{y} \mapsto 1$) shows that the total exponents of $u_+$ and $u_-$ differ by~$\pm 1$. We cannot have $u_+ = x^i$ ($i \neq 0$) and $u_- = y^j$ ($j \neq 0$) (or vice versa), because~\eqref{eq:sl2-rep} gives
\[
  \tr\bigl(\rho(\overline{x}^i \overline{y}^{-j})\bigr)
  = \tr\begin{pmatrix} 1 + i j & i \\ j & 1 \end{pmatrix} = 2 + i j,
\]
whereas any conjugate of $\rho(\overline{y}^{\pm 1})$ has trace~$2$, forcing $i j = 0$. Thus $u_+, u_-$ are consecutive powers of the same letter. Conversely, $\overline{x} = \overline{c}\,\overline{y}\,\overline{c}^{-1}$ in $B_3$ ($c = y x$), so $\pm(\overline{x}^{k+1} - \overline{x}^k) = \pm \overline{x}^k \overline{c}(\overline{y} - 1)\overline{c}^{-1}$ and $\pm(\overline{y}^{k+1} - \overline{y}^k) = \pm \overline{y}^k(\overline{y} - 1)$ both satisfy~(1). For $p = x^n - y^{n+1}$, one exponent vanishes precisely when $n \in \{0,-1\}$, and right multiplication by $Y^{n+1}$ gives the identical condition for $r_n - 1$.
\end{proof}

Proposition~\ref{prop:fixed-braid} excludes a partner for this particular $T$ even at $\AK(1)$, $\AK(2)$ and $\AK(-2)$, where ordinary paths exist. It imposes no such general requirement on the power row. For example, at $n=1$ put $p=x-y^2$. Direct expansion gives
\begin{equation}\label{eq:power-control}
  s=\alpha\cdot p+y^4 u,\qquad \alpha=R_{yx}+L_{y^3}-L_y R_y.
\end{equation}
Keep $P=\sigma(p)=(1,-1-R_y)$ fixed and take the other row to be $\alpha P+L_{y^4}(0,1)$. The rows evaluate to $p,s$ and give an invertible matrix by triangular elimination. The same argument keeps $P=-R_y F_*$ from~\eqref{eq:power-lift} at $n=1$, since its first entry is the unit $R_y$ and its evaluation is $p$. When $|n|,|n+1|\ge2$, the character used against $BC$ in Theorem~\ref{thm:subset-table} kills the entire canonical power row, so that specific row cannot be part of a basis.

\section{Dependence Closure and Variable-Direction Obstructions}\label{sec:dependence}

We finally test whether two generalized square relations along arbitrary left and right directions can replace the three canonical squares needed in Theorem~\ref{thm:subset-table} when $n \ge 2$. Continue with $S = \Z$, $R = \Z[F]$, and $\La = \Z[F \times F]$, fix $n \ge 2$ with $m = n + 1 \ge 3$, and set $H = \langle r_n, b \rangle \le F$. For any $g,v \in F$, define
\begin{equation}\label{eq:var-square}
  S(g,v) = L_g \sigma(v - 1) - \sigma\bigl(g(v - 1)\bigr) \in \ker \ev \subseteq \La^2,
\end{equation}
so that $A = S(x,x)$, $B = S(x,y)$, $C = S(y,x)$, and $D = S(y,y)$.

\begin{proposition}\label{prop:dependence-directions}
Let $n \ge 2$ and $H = \langle r_n, b \rangle \le F$.
\begin{enumerate}
\item The subgroup $H$ is free of rank two on $\{r_n, b\}$ and is dependence-closed in $F$~\cite[Definition~1.7]{RV2024}: for every $v \in F \setminus H$, the natural homomorphism $H * \langle v \rangle \to F$ is injective \textup{(}equivalently, $\{r_n, b, v\}$ is a free basis of $\langle H, v \rangle$\textup{)}.
\item No conjugate in $F$ of a nonzero power of a primitive element of $F$ belongs to $H$.
\item Let $(g_1,g_2)$ be any free basis of $F$, and let $v_1,v_2 \in F$ satisfy $v_i \notin H$ and $g_i v_i g_i^{-1} \notin H$ for $i = 1,2$ \textup{(}in particular, this holds whenever neither $v_1$ nor $v_2$ is conjugate into $H$, including all nonzero powers of ambient primitive elements\textup{)}. Then the four rows $\sigma(r_n - 1), \sigma(b - 1), S(g_1,v_1), S(g_2,v_2)$ do not span $\La^2$ on the left.
\end{enumerate}
\end{proposition}

\begin{proof}
We use Stallings's folded labelled graphs~\cite[\S\S3.2--3.3, 4.4, 5.3--5.4, pp.~554--558]{Stallings1983}, equipping each positive directed edge labelled $x$ or $y$ with its formal inverse labelled $X$ or $Y$. In a folded graph, each letter acts as a partial bijection on vertices, reduced paths read reduced words, and identifying two edges sharing origin and label preserves the subgroup read at the base vertex. The general dependence algorithm of Rosenmann and Ventura~\cite[arXiv v2, Theorem~4.1 and proof, pp.~12--13]{RV2024} uses vertex identifications. We analyze these identifications uniformly for the present family.

\emph{Proof of~\textup{(1)}.}
Construct a graph $\Gamma_H$ on $n + m + 3$ vertices as follows: take a path $O = A_0 \xrightarrow{x} A_1 \xrightarrow{x} \cdots \xrightarrow{x} A_n = E$ of length~$n$ and a path $O = B_0 \xrightarrow{y} B_1 \xrightarrow{y} \cdots \xrightarrow{y} B_m = E$ of length~$m$ sharing only their endpoints $O$ and $E$, and adjoin three fresh vertices $P, Q', T'$ with the four directed edges
\begin{equation}\label{eq:detour-edges}
  A_1 \xrightarrow{y} P \xrightarrow{x} T', \qquad
  B_1 \xrightarrow{x} Q' \xrightarrow{y} T'.
\end{equation}
Because $n \ge 2$ and $m \ge 3$, $A_1$ and $B_1$ are interior vertices distinct from $O$ and $E$; every vertex of $\Gamma_H$ has at most one incoming and at most one outgoing $x$-edge and $y$-edge, so $\Gamma_H$ is folded, connected, and free of degree-one vertices. Since $\Gamma_H$ has $n + m + 3$ vertices and $(n + 2) + (m + 2) = n + m + 4$ positive edges, $\pi_1(\Gamma_H, O)$ has rank~$2$, and deleting $A_{n-1} \xrightarrow{x} E$ and $P \xrightarrow{x} T'$ yields a spanning tree whose two fundamental circuits read $r_n = x^n Y^m$ and $b = x y x Y X Y$ from $O$. Thus $H = \pi_1(\Gamma_H, O)$ is freely generated by $\{r_n, b\}$.

Observe first that $\langle H, x \rangle = H * \langle x \rangle$ and $\langle H, y \rangle = H * \langle y \rangle$. Indeed, collapsing $A_0,\dots,A_n$ to $O$ and folding produces a folded graph $\Gamma_{H,x}$ on $m + 1$ vertices consisting of a directed $y$-cycle of length~$m$ at $O$, an $x$-loop at $O$, an $x$-edge from the next $y$-cycle vertex to a vertex $Z$, and a $y$-loop at $Z$. Its fundamental group at $O$ is free of rank~$3$ with spanning-tree basis $\{x, y^m, y x y X Y\}$, which is Nielsen-equivalent to $\{x, r_n, b\}$ since $r_n = x^n y^{-m}$ and $b = x(y x y X Y)^{-1}$. Exchanging $x \leftrightarrow y$ and $n \leftrightarrow m$ (using $n \ge 2$) gives $\langle H, y \rangle = H * \langle y \rangle$. Moreover, if $v \in \langle H, x \rangle \setminus H$, then in the covering graph of the three-circle wedge $F(r_n, b, x)$ corresponding to $\langle H, v \rangle$, the base vertex already carries loops for $r_n$ and $b$; because $v \notin H$, the core contains at least one additional independent circuit, so $\rk \langle H, v \rangle \ge 3$, and since $\langle H, v \rangle = \langle r_n, b, v \rangle$ is three-generated, Hopficity of $F_3$ (see Remark~\ref{rem:sidedness-ranks}) implies that $\{r_n, b, v\}$ is a free basis. The same holds for $v \in \langle H, y \rangle \setminus H$.

Now take an arbitrary reduced word $v \in F \setminus H$. Read the longest available prefix of $v$ from $O$ in $\Gamma_H$ (ending at $U_1$) and the longest available prefix of $v^{-1}$ from $O$ in $\Gamma_H$ (ending at $U_2$). If the sum of their lengths is strictly less than $|v|$, write $v = v_1 w v_2^{-1}$ in reduced form with $|w| \ge 1$; attaching a path labelled $w$ from $U_1$ to $U_2$ and folding (if $U_1 = U_2$ and $w$ begins and ends with inverse letters, $w$ folds to a stem disjoint from $\Gamma_H$ at $U_1$ plus a nonempty cyclically reduced loop) increases $|E_+| - |V| + 1$ from $2$ to $3$. Otherwise the two readings meet or overlap; splitting $v = u_1 u_2^{-1}$ at a common position gives vertices $X_1, X_2$ of $\Gamma_H$ reached from $O$ by $u_1, u_2$. We have $X_1 \neq X_2$ because $v \notin H$, and adjoining $v$ identifies $X_1$ with $X_2$ and folds.

Form the pair-graph $\mathcal{P}(\Gamma_H)$ whose vertices are unordered pairs $\{Y_1, Y_2\}$ of distinct vertices of $\Gamma_H$, with a directed edge $\{Y_1, Y_2\} \xrightarrow{g} \{Z_1, Z_2\}$ ($g \in \{x,y\}$) whenever $Y_1 \xrightarrow{g} Z_1$ and $Y_2 \xrightarrow{g} Z_2$ in $\Gamma_H$. Identifying $X_1 \sim X_2$ propagates along the connected component $\mathcal{C}$ of $\{X_1, X_2\}$ in $\mathcal{P}(\Gamma_H)$. If $\mathcal{C}$ meets a same-path pair $\{A_i, A_{i'}\}$ ($0 \le i < i' \le n$), then since the folded-graph morphism $\Gamma_H \to \Gamma_{H,x}$ identifies all $A$-vertices with $O$ and preserves equality backward and forward along $\mathcal{P}(\Gamma_H)$, $X_1$ and $X_2$ have equal image in $\Gamma_{H,x}$, placing $v \in \langle H, x \rangle \setminus H$; symmetrically, meeting $\{B_j, B_{j'}\}$ places $v \in \langle H, y \rangle \setminus H$. Apart from parallel steps within the $A$-path or within the $B$-path, the complete list of edges of $\mathcal{P}(\Gamma_H)$ is
\begin{equation}\label{eq:pair-edges}
\begin{array}{lll}
  \{A_i, P\} \xrightarrow{x} \{A_{i+1}, T'\}, &
  \{A_i, B_1\} \xrightarrow{x} \{A_{i+1}, Q'\}, &
  \{B_1, P\} \xrightarrow{x} \{Q', T'\}, \\[3pt]
  \{B_j, Q'\} \xrightarrow{y} \{B_{j+1}, T'\}, &
  \{B_j, A_1\} \xrightarrow{y} \{B_{j+1}, P\}, &
  \{A_1, Q'\} \xrightarrow{y} \{P, T'\},
\end{array}
\end{equation}
where $0 \le i < n$ and $0 \le j < m$. Because $A_0 = B_0 = O$, the middle column at $i = 0$ ($\{B_0, B_1\}$) and $j = 0$ ($\{A_0, A_1\}$) already lies in the same-path components, as does the right-hand column of~\eqref{eq:pair-edges} via $\{A_0, A_1\} \xrightarrow{y} \{B_1, P\}$ and $\{B_0, B_1\} \xrightarrow{x} \{A_1, Q'\}$. Among all remaining edges ($0 \le i < n$ and $0 \le j < m$ in column~1; $1 \le i < n$ and $1 \le j < m$ in column~2), pairs share a vertex pair only at the two joins
\[
  \{A_{n-1}, P\} \xrightarrow{x} \{E, T'\} \xleftarrow{y} \{B_{m-1}, Q'\}, \qquad
  \{A_2, Q'\} \xleftarrow{x} \{A_1, B_1\} \xrightarrow{y} \{B_2, P\}.
\]
Since $n \ge 2$ and $m \ge 3$ (so $B_2 \neq E$ even when $n = 2$ gives $A_2 = E$), each of these two three-pair components uses six pairwise distinct vertices of $\Gamma_H$, and every other surviving component is either a single edge between two disjoint pairs or an isolated pair. Thus $\mathcal{C}$ is a tree of $k \ge 1$ pairwise disjoint vertex pairs. Collapsing each pair of $\mathcal{C}$ removes $k$ vertices and folds the $k - 1$ edges of $\mathcal{C}$; because the equivalence classes have size at most~$2$ and every same-label coincidence between paired vertices is already an edge of $\mathcal{C}$, the resulting quotient graph is completely folded of rank $(n + m + 4 - (k - 1)) - (n + m + 3 - k) + 1 = 3$. By Hopficity of $F_3$, $\{r_n, b, v\}$ freely generates $\langle H, v \rangle$.

\emph{Proof of~\textup{(2)}.}
Every cyclically reduced primitive word in $F(x,y)$ uses each generator with at most one sign~\cite[arXiv v2, Proposition~1.2, p.~3]{HW2011} (see also~\cite{CMZ1981}). Indeed, cyclically reduced conjugates differ by cyclic permutation. The sign restriction also holds for any nonzero power $w_0^k$ of a cyclically reduced primitive $w_0$. Conjugacy classes of nontrivial elements of $H$ correspond to cyclically reduced circuits in the core graph $\Gamma_H$. Any reduced circuit entering $P, T'$, or $Q'$ must traverse the entire degree-two arc~\eqref{eq:detour-edges} (reading $y x Y X$ or $x y X Y$), which contains both signs of $x$ and both signs of $y$. Hence a one-sign circuit in $\Gamma_H$ avoids $\{P, T', Q'\}$ and must be a nonzero power of the outer circuit $x^n Y^m$. Because $\gcd(n,m) = \gcd(n, n + 1) = 1$, $x^n Y^m$ is not a proper power in $F$, and a primitive element is not a proper power either. Two equal periodic cyclic words have the same shortest repeating block up to rotation, so $w_0$ must be conjugate to $(x^n Y^m)^{\pm 1}$. However, $F/\ncl{x^n Y^m}_F$ maps onto the nonabelian (hence noncyclic) free product $C_n * C_m$ since $n \ge 2$ and $m \ge 3$, whereas killing a primitive element of $F$ yields $\Z$. This contradiction proves~(2).

\emph{Proof of~\textup{(3)}.}
Consider the right $R$-module $M = I/\bigl((r_n - 1)R + (b - 1)R\bigr)$. By telescoping products in $H = \langle r_n, b \rangle$, $M$ identifies with the augmentation kernel of the right coset permutation module $\Z[H \backslash F]$; in particular, $[q] = [x - 1] \neq 0$ in $M$ since $x \notin H$. For any $v \in F \setminus H$, the right $R$-linear map $\iota_v \colon R \to M$, $z \mapsto [(v - 1)z]$, represents the incidence boundary of the directed edges $H w \to H v w$ ($w \in F$) on right cosets. A circuit reads successive left multiplications by $v^{\pm1}$ with changes of representative by elements of $H$ between them. An identity change between opposite signs would immediately retrace the same edge. Thus on a nonempty reduced circuit, after combining adjacent powers separated by identity changes, a reduced free-product word with a $v$-syllable would represent an element of $H$. This contradicts~(1). The graph is a forest, so its boundary is injective on finite chains by leaf removal.

Under the hypotheses of~(3), for each $i \in \{1,2\}$ both $\iota_{v_i} \colon z \mapsto [(v_i - 1)z]$ and $\theta_i \colon z \mapsto [g_i(v_i - 1)z] = [(g_i v_i g_i^{-1} - 1)(g_i z)]$ are injective right $R$-module homomorphisms $R \hookrightarrow M$. Take one copy $M_w$ of the right $R$-module $M$ at each vertex $w \in F$ of the Cayley tree of $F$ with respect to the free basis $(g_1,g_2)$, and along each edge $w \to w g_i$ ($i = 1,2$) identify $([(v_i - 1)z])_{w g_i} \in M_{w g_i}$ with $([g_i(v_i - 1)z])_w \in M_w$ for all $z \in R$. Because adjoining a leaf to a finite subtree performs a pushout of right $R$-modules along two injections, every vertex copy $M_w$ embeds injectively into the colimit right $R$-module $\widetilde{M}$. Left translation $L_u((m)_w) = (m)_{u w}$ ($u \in F$) preserves the edge identifications and commutes with the right $R$-action, making $\widetilde{M}$ a left $\La$-module under $(g,h) \cdot \xi = (L_g \xi) \cdot h^{-1}$. Define a left $\La$-module homomorphism $\Phi \colon \La^2 \to \widetilde{M}$ on the standard basis by $\Phi(1,0) = ([q])_1$ and $\Phi(0,1) = ([u])_1$. Then $\Phi(\sigma(z)) = ([z])_1$ for every $z \in I$, so $\Phi(\sigma(r_n - 1)) = 0$, $\Phi(\sigma(b - 1)) = 0$, and
\[
  \Phi\bigl(S(g_i, v_i)\bigr)
  = L_{g_i}([v_i - 1])_1 - ([g_i(v_i - 1)])_1
  = ([v_i - 1])_{g_i} - ([g_i(v_i - 1)])_1 = 0
\]
for $i = 1,2$, while $\Phi(1,0) = ([q])_1 \neq 0$ in $M_1 \hookrightarrow \widetilde{M}$. Hence $\Phi$ is nonzero and the four rows cannot span $\La^2$.
\end{proof}

\begin{corollary}\label{cor:same-left-letter}
Let $n \ge 2$ and $H = \langle r_n, b \rangle \le F$. For every element $g \in F$, we have $\langle r_n, b, g \rangle \neq F$, and the rows $\sigma(r_n - 1), \sigma(b - 1)$ together with the entire family $\{S(g,v) : v \in F\}$ fail to span $\La^2$ on the left.
\end{corollary}

\begin{proof}
If $g \in H$, then $\langle H, g \rangle = H \neq F$ since $x \notin H$; if $g \notin H$, Proposition~\ref{prop:dependence-directions}(1) gives $\rk \langle H, g \rangle = 3 \neq 2 = \rk F$, so $\langle H, g \rangle \neq F$ in all cases. Let $N_g = \langle g^j H g^{-j} : j \in \Z \rangle \le \langle H, g \rangle \lneqq F$, and let $M_g = I / I_{N_g} R$ be the reduced right coset module on $N_g \backslash F$, which is nonzero because $N_g \neq F$. Since $g$ normalizes $N_g$, left multiplication $z \mapsto g z$ preserves $I_{N_g} R$ and induces a right $R$-module automorphism $\alpha_g$ of $M_g$ with $\alpha_g([z]) = [g z]$. Let the cyclic subgroup $\langle g\rangle$ act on $M_g$ on the left via $\alpha_g$. This is well defined since $F$ is torsion-free and $\alpha_1$ is the identity. Induce this action to $F$ on
\[
  \widetilde M_g=\Z[F]\otimes_{\Z[\langle g\rangle]}M_g .
\]
The first factor is free as a right $\Z[\langle g\rangle]$-module with a coset basis containing $1$. Hence $m\mapsto1\otimes m$ embeds $M_g$. The right $R$-action on the second factor commutes with the induced left action, giving a left $\La$-module. Define $\Phi\colon\La^2\to\widetilde M_g$ by sending the standard basis to $1\otimes[q]$ and $1\otimes[u]$. Then $\Phi(\sigma(z))=1\otimes[z]$ for all $z\in I$, so the two relator lifts die. For every $v\in F$, the tensor relation $g\otimes[v-1]=1\otimes[g(v-1)]$ kills $S(g,v)$. Since $[q],[u]$ generate $M_g\ne0$ on the right, $\Phi\ne0$.
\end{proof}

\section{Verification and Reproducibility}\label{sec:checks}

We conclude by recording the explicit conversion formula producing the five-entry dual row $\lambda$ in Theorem~\ref{thm:eight-ops} and summarizing the reproducible computational checks accompanying this manuscript.

\subsection*{Explicit formula for the dual row}
To compute $\lambda$ concretely from Step~2 of Theorem~\ref{thm:laurent}, carry a five-entry left-coefficient vector in $(A,B,C,\sigma(p),\sigma(s))$ for each certified element of $I$, updating right products by $\sigma(v w) = R_w \sigma(v)$, left $x^{\pm 1}$-shifts by the first line of~\eqref{eq:shift-identities}, and restricted $y$-prefixes on $q z'$ by $J \sigma(q z') - \sigma(y q z') = R_{z'} C$. For example, setting $D_1 = d c - \delta$, $D_2 = \delta a - g(x)\delta$, and $D_3 = D_1(1 - X)$, the cancellation step for $d \delta$ and the subsequent derivation of $q^2$ evaluate the exact identities
\[
  d \delta = \bigl(D_3 a - a D_3 + D_2(1 - X)\bigr)x, \qquad
  q^2 = h(x)^{-1}(q D_1 + q \delta)c^{-1}.
\]
Let $(a_0, b_0, c_0, p_0, s_0) \in \La^5$ be the resulting coefficient row for $u$, so that $(0,1) = a_0 A + b_0 B + c_0 C + p_0 \sigma(p) + s_0 \sigma(s)$. In the Akbulut--Kirby power case $p = x^n - y^{n+1}$, expand $T - \sigma(b - 1) = h_1 A + h_2 B$ and $F_* - \sigma(-p Y^n) = z_1 A + z_2 B$ along $\langle x \rangle \le F$, and put $\rho = p_0 R_{y^n}$ and $\mu = s_0 R_{y x y}$. Substituting $\sigma(b - 1) = R_{(y x y)^{-1}}\sigma(s)$ and $\sigma(-p Y^n) = -R_{Y^n}\sigma(p)$ into the expression for $(0,1)$ and applying $\gamma$ (keeping all noncommuting factors in the stated order) yields
\begin{equation}\label{eq:lambda-recipe}
  \lambda = \bigl(a_0 + \rho z_1 - \mu h_1,\ -b_0 - \rho z_2 + \mu h_2,\ c_0,\ 0,\ -\rho\bigr),
\end{equation}
satisfying $\lambda_3 = 0$ and $\lambda \kappa = 1$.

\subsection*{Reproducible finite checks and scope}
The results rest on the written proofs. Table~\ref{tab:checks-summary} lists finite checks with the Python script \texttt{verify\_h33.py}. In the table, $\mathcal L$ stacks $A,B,C,\sigma(p),\sigma(s)$, and $P$ records the two coefficient rows for $q,u$. The separate historical count of $46{,}802$ terms comes from a different normalized derivation of the dual for the same column.

For reproducibility, here is the alternate column tested at $n=3$. Set
\[
   B'=tR_x-R_{xy}-t,\qquad M'=P_3(t)t^{-1},\qquad
   D'=-M' B'-P_4(J).
\]
Then $s=t\cdot q+B'\cdot u$ and $p=M'\cdot s+D'\cdot u$. Take the final coordinates of $(1,-M',-D')$ and
\[
   (0,a t^{-1},d-a t^{-1} B')\quad\text{for }(a,d)=A,D,-B,C
\]
in that order. To obtain the short multiplier row, expand the syzygy
\[
  \bigl(-(R_{yx}-JR_x+L_{yx}),\ t^2+tR_y+R_y^2,\ -L_{yx}R_{y^3}\bigr)
\]
of $(p,s,u)$ in these five rows. The syzygy follows by expansion. Subtract the corresponding left multiple of the first row to clear the first coordinate, then express the remaining relation on $(s,u)$ in the square basis after replacing $s$ by $t\cdot q+B'\cdot u$. The product with the alternate column is the displayed last coordinate, a unit. This calculation does not shorten the dual for~\eqref{eq:kappa-closed}.

In \texttt{small.tsv}, each row $(i,g,h,k)$ with $i \in \{0,1,2,4\}$ and $k \in \Z \setminus \{0\}$ (writing `\texttt{.}' for the empty word) encodes the term $k L_g H_h = k(g,h) \in \La$ in entry $\lambda_i$ of~\eqref{eq:lambda-recipe} for $n = 3$. None of the support sizes $4{,}609$, $46{,}802$, or $36$ (the last on an alternate five-entry column with all five dual slots occupied) is claimed to be minimal. We obtain no decision of the ordinary or stable Andrews--Curtis question for $\AK(3)$.

\clearpage
\begin{table}[!htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\caption{Summary of deterministic offline verification checks executed by \texttt{verify\_h33.py}. None of these finite computations substitutes for the all-index written proofs.}\label{tab:checks-summary}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.49\textwidth}@{}}
\toprule
Component checked & Printed location & Verified instances and mutation controls \\
\midrule
Bimodule sidedness and Fox intertwiner & Definition~\ref{def:bimodule}, Lemma~\ref{lem:squares-basis}, Remark~\ref{rem:left-right-fox} & Associativity of $(g,h)\cdot v = g v h^{-1}$, $R_a R_b = R_{b a}$, shift laws~\eqref{eq:shift-identities}, and left-to-right Fox square transformations \\
Laurent splitting, eight shears, and syzygy basis & Theorems~\ref{thm:ak-freeness}, \ref{thm:laurent}, and~\ref{thm:eight-ops}, \eqref{eq:lambda-recipe} & Exact $P \mathcal{L} = I_2$, $E \kappa = e_3$, $E^{-1} e_3 = \kappa$, and zero evaluation on $(r_n - 1, b - 1)$ for $-4 \le n \le 4$ ($BCD$ swap verified for $-3 \le n \le 2$); nonmonomial $f$ over $\Z$; unit $1 + 2 z$ over $\Z/4\Z$; nonunit gap rejected; canonical Peiffer and centralizer syzygies decomposed for $-2 \le n \le 2$ (expanded basis product at $n = 0$) \\
Archived $\AK(3)$ duals and alternate column & Section~\ref{sec:checks}, \eqref{eq:kappa-closed}, \eqref{eq:lambda-recipe} & \texttt{small.tsv} has supports $(1184,2514,254,0,657)$ ($4{,}609$ terms, $\ell_1$-sum $4{,}623$) and basis support pairs $(9054,9896)$, $(8829,9657)$, $(11356,12409)$, $(10516,11532)$ for the four basis rows; alternate column $(11,6,2,6,4)$ has $36$-term dual $(3,6,13,12,2)$ multiplying to $-L_{y x}R_{y^3}$; reversed factor order, sign flips, and uninverted right words rejected \\
Sixteen-subset square classification & Theorem~\ref{thm:subset-table}, Table~\ref{tab:subsets} & Exact $\Z[F \times F]$ identities at $n \in \{0,-1,-2,1\}$; all $16$ subsets tested across $18$ signed indices ($220$ obstructed cases), including $\AK(4)$ $ABD$ modulo~$11$ and $n \in \{1,-2\}$ modulo~$5$ \\
Rank-two lifting and $B_3$ trace tests & Propositions~\ref{prop:mod3-factor} and~\ref{prop:fixed-braid} & For the Step~2 trace, vanishing first column of $\chi(U)$ and explicit local lift $\chi(T_0) + \overline{H}\chi(S_o) = I_2$ over $\F_3$ for $-3 \le n \le 3$; $\SL_2(\Z)$ distinctness and $\tr(\rho(\overline{x}^i \overline{y}^{-j})) = 2 + i j$ for $-10 \le i,j \le 10$ \\
Stallings pair-graph and dependence closure & Proposition~\ref{prop:dependence-directions}, Corollary~\ref{cor:same-left-letter} & Folded rank~$2$ of $\Gamma_H$, rank~$3$ on all vertex-pair merges, disjoint-pair tree structure of non-same-path components for $2 \le n \le 8$, exhaustive reduced-word check $|v| \le 6$ for $2 \le n \le 4$, and rank-two merges at $(1,2)$ and overlapping pairs at $(2,2)$ \\
\bottomrule
\end{tabular}
\end{table}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}